\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\allowdisplaybreaks
\usepackage{enumitem,booktabs,tabularx,graphicx}
\setlist{leftmargin=1.75em,topsep=5pt,itemsep=3pt}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{HTML}{123650}
\definecolor{sea}{HTML}{006456}
\definecolor{wine}{HTML}{802B38}
\usepackage[hypertexnames=false,colorlinks,linkcolor=wine,citecolor=sea,urlcolor=ink,
 linktocpage,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,
 pdftitle={Effective Strong Bombieri--Lang and Integral Points on Surfaces},
 pdfauthor={Kun He and Wenjie Jian},
 pdfsubject={Kun He (Renmin University of China) and Wenjie Jian (Beijing Institute of Technology)},
 pdfkeywords={Vojta inequality, exceptional locus, integral points, Campana specialness}]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\usepackage{thmtools,thm-restate}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\OO}{\mathcal O}
\newcommand{\M}{\mathcal M}
\newcommand{\U}{\mathcal U}
\newcommand{\bk}{\bar\kappa}
\newcommand{\Sha}{\mathrm{Sha}}
\newcommand{\VV}{\textup{(V)}}
\newcommand{\GG}{\textup{(G)}}
\newcommand{\SSha}{\textup{(S)}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\divi}{div}
\DeclareMathOperator{\Sel}{Sel}

\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Nm}{Nm}
\title{\textbf{Effective Strong Bombieri--Lang\\[3pt] and Integral Points on Surfaces}}
\author{Kun He\\[2pt]\small Renmin University of China\\
\small\href{mailto:hekun2023@ruc.edu.cn}{\texttt{hekun2023@ruc.edu.cn}}
\and Wenjie Jian\\[2pt]\small Beijing Institute of Technology\\
\small\href{mailto:1120233310@bit.edu.cn}{\texttt{1120233310@bit.edu.cn}}}
\date{}
\usepackage{needspace,etoolbox}
\newcommand{\keepstatement}[1]{\BeforeBeginEnvironment{#1}{\Needspace{4\baselineskip}}}
\forcsvlist{\keepstatement}{theorem,lemma,proposition,corollary,example,definition,restatable}
\pretocmd{\subsection}{\Needspace{7\baselineskip}}{}{}
\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\begin{document}
\pagenumbering{roman}
\maketitle
\begin{abstract}
A height bound outside a computable closed set can miss points on the complement of the intrinsic Lang exceptional locus.
We combine OpenAI's effective truncated Vojta inequality with our earlier geometric algorithm to compute height constants on the intrinsic open over number fields for each positive rational slope below the geometric threshold and each degree bound.
We list rational points there for empty boundary over finitely generated fields of characteristic zero, and sections of specified models over finitely generated domains whose generic points lie in this open.
We recover possible lifts from one closed fibre and recurse on the exceptional part of the total space.
On surfaces of log general type and smooth nonspecial surfaces over number fields, we describe all sections of the given model and, for projective surfaces, all rational points, including those on exceptional curves.
For complete genus-one branches we use OpenAI's finiteness theorem for Tate--Shafarevich groups.
We determine height growth orders and decide both Campana specialness and weak specialness of smooth surfaces.
\end{abstract}

\clearpage
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\pagenumbering{arabic}
\section{Introduction}\label{sec:intro}

Suppose a surface comes with a bound for the heights of its rational points outside a finite list of curves. How much more information would one need to compute the set of rational points? The answer depends on what one wants to do with the curves. A curve of genus at least two calls for a second height bound. A rational curve might account for almost all the points of bounded height. A curve with no rational points might become essential after a finite extension. Even a singular point with no rational branch above it can be a solution.

In higher dimension the same distinction arises before one reaches curves. A truncated height inequality can discard an arbitrary proper closed subset, including subvarieties that themselves carry useful height inequalities. The strong form of Bombieri--Lang singles out a much more specific open set by testing \emph{all} geometric subvarieties. Once that open is known, one still has to compute the constants or find a different way of recognizing when a list is complete. Over a function field even a finite list of possible values of a point under specialization gives no immediate stopping rule for the search for its lifts.

We study both questions. First we compute finite lists on the intrinsic open in arbitrary dimension. Then, over number fields, we continue inside the discarded set on surfaces. Our output there includes parametrizations of infinite sets and a decision whether any solution exists. The same description applies whenever one can put all solutions on a computable union of curves and points. We obtain such a union for every smooth surface that fails Campana specialness, including cases where it must vary with the field and the allowed primes.

\subsection{The intrinsic open and the results we use}

We use explicit fields finitely generated over $\Q$. For a geometrically integral projective variety $X/K$ and a proper closed subset $D$ (possibly empty), put $Y=X\setminus D$. For each integral closed $W\subset X_{\bar K}$ meeting $Y$, take a projective resolution $f:V\to W\hookrightarrow X_{\bar K}$ with $\Delta=(f^{-1}D)_{\rm red}$ a simple normal crossings divisor. We call $W$ of log general type relative to $D$ if $K_V+\Delta$ is big. This convention resolves interior singularities without adding the exceptional divisors over the interior to the boundary. Define
\begin{equation}\label{eq:locus}
 E(X,D)=D\ \cup\!
 \bigcup_{\substack{W\cap Y\ne\varnothing,\ \dim W>0\\
                     W\text{ fails the test above}}} W,\qquad
 U=X\setminus E(X,D).
\end{equation}
The pair is of log general type when $X_{\bar K}$ passes the test. For smooth open varieties we write $\bk$ for the Iitaka dimension of the log canonical divisor on a smooth projective compactification with simple normal crossings boundary.

\paragraph{Three results from the literature.}
We separate the role of the geometric computation from that of the two arithmetic theorems.
\begin{itemize}
\item \VV\ denotes OpenAI's effective truncated Vojta inequality \cite[Theorem A]{V}. For a smooth integral projective variety over a number field, a reduced normal crossings boundary, a big error bundle and specified height presentations, it computes a proper exceptional set and a constant, uniformly up to a prescribed relative degree. We give the precise inequality in \Cref{sec:heights}.
\item \GG\ denotes the geometric algorithm of He and Jian \cite[Theorem 1.1]{HJ}. It computes equations for \eqref{eq:locus} compatibly with algebraically closed field extensions. When the pair is of log general type, it also computes the positive coefficient in \eqref{eq:geometric} for a given ample bundle. We verify its geometric premise below.
\item \SSha\ denotes finiteness of $\Sha(A/K)$ for elliptic curves over number fields, the dimension-one case of OpenAI \cite[Theorem 1.1]{TS}. We use it only for the Jacobians of complete genus-one branches. A test for solubility of the torsor and generators in the soluble case can replace it.
\end{itemize}

\paragraph{The model comparison for \GG.}
The premise in \cite[Theorem 1.1]{HJ} concerns a smooth projective complex variety $T$ with reduced simple normal crossings boundary $\Delta$ and pseudoeffective $J=K_T+\Delta$. This pair is log canonical. OpenAI \cite[Theorem 11.1 and Lemma 2.2]{GM} gives a good log minimal model $(T',\Delta')$ and, on a common resolution $p:W\to T$, $q:W\to T'$, the comparison
\[
 p^*J=q^*(K_{T'}+\Delta')+R,\qquad R\ge0,\quad R\ \text{$q$-exceptional}.
\]
Here one uses the $\Q$-factorial model in the construction of \cite[Proposition 2.5]{GM}. The adjoint on this model is rational, since the boundary is the transform of $\Delta$ with coefficient one on extracted divisors. To pass from real semiampleness to a generated multiple, express the adjoint as a positive real combination of pullbacks of ample Cartier divisors up to a real combination of principal divisors. Equality of prime coefficients on the finite union of supports is a rational linear system. Rational solutions are dense in its real solution space, so we can keep the ample coefficients positive. Clearing denominators and taking a further multiple gives a generated bundle $N$ with $mp^*J\sim q^*N+mR$, where $mR$ is integral. This supplies the comparison used in the geometric algorithm. No effective bound on $m$ is required.

\subsection{Main results}

An integral input over a field $F$ consists of a finitely generated $\Z$-domain $R\subset F$ with $\Frac R=F$, a separated finite type $R$-scheme $\M$, and an explicit identification $\M_F\simeq Y_F$. Write $\M(R)$ for sections on the whole base. We identify them with their generic points when convenient. The input convention is detailed in \Cref{sec:models}.

\begin{restatable}[Lists on the intrinsic open]{theorem}{listthm}\label{thm:list}
Given a projective pair $(X,D)/K$ of log general type as above and a finitely generated extension $F/K$, a single algorithm in all dimensions computes the following finite lists.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $D=\varnothing$, it returns all of $U(F)$.
\item For an integral input over $F$, it returns all sections of $\M(R)$ whose generic points belong to $U(F)$, with local formulas over $R$.
\end{enumerate}
The algorithm also gives the equations of the open by specifying its closed complement.
\end{restatable}

Each run concerns one specified extension and, in (ii), one specified model. In particular, when $D$ is empty a rational point need not extend to a section of an arbitrary model. Conversely, for nonempty boundary the unrestricted rational points of $U$ can be infinite already on a marked projective line.

There is a quantitative statement over number fields. For an ample line bundle $H$ on $X$ define, as in \cite[(1.2)]{V},
\begin{equation}\label{eq:tau}
 \tau=\inf_{W,f}\ \sup\{t\ge0: K_V+\Delta-t f^*H
                           \text{ is pseudoeffective}\},
\end{equation}
using all positive-dimensional geometric $W$ meeting $U$ and all resolutions as above. Pseudoeffectivity is membership in the closed cone of effective numerical divisor classes. Write $d(L)=\log|\Disc L|/[L:\Q]$ for a number field $L$. We use absolute logarithmic heights. Fix a proper model over the ring of $S$-integers with a specified closed boundary of generic support $D$. For $x\in Y(\bar K)$ put
\begin{equation}\label{eq:trunc}
 N_S^{(1)}(D,x)=\frac{1}{[L:\Q]}
 \sum_{\substack{w\nmid S\\ x\bmod w\ \text{on the boundary}}}
          \log\#\kappa(w),\qquad L=K(x).
\end{equation}
Here $S$ is finite and includes the archimedean places and all places omitted from the model. Every contact contributes once.

\Needspace{12\baselineskip}
\begin{theorem}[Effective constants]\label{thm:height}
Let $(X,D)$ be as in \Cref{thm:list} over a number field $K$, with $\dim X>0$. Given a presentation of $h_H$ by a difference of generated bundles with generating tuples, model data as in \eqref{eq:trunc}, and an integer $r\ge1$, one can compute positive rationals $c,C$ such that
\begin{equation}\label{eq:target}
 c h_H(x)\le d(K(x))+N_S^{(1)}(D,x)+C
 \quad\text{for all }x\in U(\bar K),\quad [K(x):K]\le r.
\end{equation}
One may take half the geometric coefficient returned by \GG. Alternatively, for any given rational $c$ promised to satisfy $0<c<\tau$, one can compute $C$ for this $c$.
\end{theorem}

We need neither a test for the promise nor an evaluation of $\tau$. For varying degree-bounded fields the discriminant in \eqref{eq:target} need not stay bounded. The degree quantifier in this theorem gives no single finite list over those fields.

\paragraph{All points on a surface.}
For a fixed number field $K$ we now take $F=K$ in the integral input. For a quasi-projective $Y$ use a projective closure $X$ with $D=X\setminus Y$. Fix a projective embedding of $X$ and denote its absolute multiplicative height by $\mathsf H$. A \emph{finite description} consists of a finite list and finitely many normalization maps on curves, each with an explicit parameter set as in \Cref{tab:types} and finitely many exclusions. All membership conditions refer to the original input. For smooth $Y$, geometric Campana specialness means the absence over $\bar K$ of a dominant rational map of general type to a positive-dimensional target, using the minimum fibre multiplicities on all models as specified in \Cref{sec:special}.

\begin{theorem}[Full surface description]\label{thm:surface}
Let $Y$ be a geometrically integral quasi-projective surface over a number field $K$. Suppose either that $(X,D)$ is of log general type or that $Y$ is smooth and geometrically not Campana-special. Given an integral input, we compute a finite description of all of $\M(R)$. For projective $Y$ we can instead take all of $Y(K)$ without a model condition. In both cases we compute the Zariski closure in $X$, decide emptiness and finiteness, and list the points if finite. Otherwise we compute rational exponents $a,b$ such that the set of generic points $\Sigma$ satisfies
\[
 \#\{x\in\Sigma:\mathsf H(x)\le T\}\asymp T^a(\log T)^b
 \qquad(T\to\infty).
\]
The algorithm uses \VV\ and invokes \SSha\ only for complete genus-one branches. It does not use \GG. For affine $Y$ no complete curve occurs, so \VV\ suffices.
\end{theorem}

The comparison constants may depend on the entire input. We do not compute a leading term. In the smooth case we give a separate algorithm using classical surface theory for recognizing the geometric hypothesis, including a test for weak specialness (\Cref{thm:special}). The two tests can differ even on an affine plane open.

\paragraph{Uniform exceptional sets.}
For affine surfaces we also determine when a \emph{single} proper closed subset works up to finitely many points for each extension and set of places (\Cref{thm:affine}). This holds exactly in log general type. The forward proof uses \VV\ and \GG, while the converse uses classical surface theory. In the other cases a computable degree bound and one fixed set of allowed places suffice to defeat every proposed closed subset. The extension witnessing failure may depend on that subset. We prove potential density over one fixed extension in log Kodaira dimension zero and for special smooth affine surfaces of negative log Kodaira dimension. The corresponding positive assertion in log Kodaira dimension one is left open here.

\subsection{Context and scope}

\paragraph{Effective finiteness.}
Theorems B and C of \cite{V} give the qualitative height and finiteness statements corresponding to \Cref{thm:height,thm:list}. Their proofs introduce the descent on discarded subvarieties and the single closed point of large degree. The discussion following Theorem C explicitly separates these results from effective finiteness on the geometric open. Our work starts with the additional data of \cite{HJ} and gives terminating recovery procedures. Related persistence results use boundedness of maps with marked values \cite[Definition 4.1 and Lemma 4.3]{Jav} or a quasi-finite period map \cite[Theorem 1.1]{JL}. A different reduction of finite enumeration to a general decision problem over number fields is given by Poonen \cite[Theorem 1.1]{Pa}.

The statement archive of Alp\"oge and collaborators \cite{AL} includes height alternatives with bounded descriptions of exceptional subvarieties and uniform covering and counting statements. In particular \texttt{SpecialWith} in the projective height namespace allows a point of large height to lie on a bounded non-general-type witness. We use none of these statements. Our outputs include inversion of specialization over fields of positive transcendence degree and extension over a specified, possibly nonnormal, base. We make no priority claim for height bounds or point counts.

\paragraph{Curves on surfaces.}
Bauer and Stoll \cite{BS} study explicit rational points on primary Burniat surfaces. Poonen \cite[Remarks 1.2--1.4]{PP} explains how a closure algorithm on varieties of general type in dimensions one and two would enter the construction of polynomial injections. We record the resulting test for a given squarefree binary form in \Cref{cor:binary}. In the integral case our uniform statement allows enlargement of the set of places. This qualification matters when comparing with Turchet's formulation \cite[Conjecture 3.1]{Tur}, which fixes the initial set.

\paragraph{Orbifold bases.}
We use Campana's perspective \cite[\S1.3]{Cam} with the quasi-projective conventions of Bartsch and Javanpeykar \cite[Definitions 1.1--1.5]{BJ}. Their Theorems A and B give a separating example and a fibration theorem under a no-divisible-fibre condition. Levin and Yasufuku \cite[Theorems 2--4]{LY} treat plane complements, including the two weights of a pencil and an implication from $abc$ for high minimum weight. The deduction of nondensity for Campana points from a truncated Vojta inequality occurs in Abramovich and V\'arilly-Alvarado \cite[Corollary 3.3]{AVA}. We compute the relevant fibration, derive a finite list of base values with explicit error control and then solve the individual curve problems on the original model. All the algorithms concern termination. No feasible time bound is asserted.

\section{Technical overview}\label{sec:overview}

We explain how the two enumeration problems fit together. For the first one, we must follow every discarded subvariety meeting a prescribed open. For the second one, reaching a union of curves changes the form of the output. We can keep a whole curve and compute which of its parameters survive the original conditions.

\subsection{Recovering a function from one value}

Consider a rational function of an indeterminate $u$ over $\Q$, with numerator and denominator of degrees at most $l$. Given a possible value $\gamma$ at an algebraic number $\theta$, solve
\[
 \sum_{j=0}^l p_j\theta^j-\gamma\sum_{j=0}^l q_j\theta^j=0
 \quad\text{in }\Q(\theta)
\]
as a linear system over $\Q$. When $[\Q(\theta):\Q]>2l$, every nonzero solution gives the same quotient. Its denominator cannot vanish at $\theta$, and the difference of cross products has degree at most $2l$. This threshold is strict for $l>0$. At a root of the Eisenstein polynomial $u^{2l}-2$, both $u^l$ and $2/u^l$ have the same value.

There are two further difficulties on replacing $\Q(u)$ by $k(C)$ for a smooth projective curve $C$. The poles of the unknown function can move, and the variety to which a point belongs varies along $C$. We treat the first by choosing one divisor of degree $l\ge M+g(C)$ for a pole budget $M$. Riemann--Roch moves every denominator into the same vector space. For the second we close the variety over $C$ and add a fixed collection of fibres to its boundary. The resulting total space is of log general type. Its geometric coefficient bounds the degrees of sections except for those lying entirely in its exceptional locus.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,box/.style={draw=ink,rounded corners=2pt,align=center,inner sep=5pt,fill=ink!4},
edge/.style={->,thick,draw=ink}]
\node[box] (start) {Input over $F=k(C)$\\$(e,n)=(\trdeg_{\Q}F,\dim X)$};
\node[box,below=6mm of start] (tot) {Marked total space $(Z,B)$\\$P=E(Z,B)|_X$};
\node[box,below left=11mm and 1mm of tot] (spec) {Value on one closed fibre\\$(e-1,n)$};
\node[box,below right=11mm and 1mm of tot] (comp) {Components over finite extensions\\$(e,\dim W)$ with $\dim W<n$};
\node[box,below=6mm of spec] (rec) {Riemann--Roch recovery};
\node[box,below=6mm of comp] (desc) {Test descent to $F$};
\node[box,below=43mm of tot,fill=sea!7,draw=sea] (test) {Check equations, intrinsic open and original base};
\draw[edge] (start)--(tot);
\draw[edge] (tot.west)-| node[pos=.28,above] {$x\notin P$} (spec.north);
\draw[edge] (tot.east)-| node[pos=.28,above] {$x\in P$} (comp.north);
\draw[edge] (spec)--(rec);
\draw[edge] (comp)--(desc);
\draw[edge] (rec.south) |- (test.west);
\draw[edge] (desc.south) |- (test.east);
\end{tikzpicture}
\caption{Recursion for one input of positive transcendence degree. The ordered pair decreases lexicographically at each recursive call. The two branches use the exceptional set of the total space. Both finish with the intrinsic open of the input.}\label{fig:recur}
\end{figure}

The key point of \Cref{fig:recur} is the right branch. If we stop with the fibre calculation we have no control over points in $P\cap U$. A proof by contradiction using the closure of the unknown points can bypass this difficulty for finiteness. Computing the entire possible obstruction $P$ lets us recurse without knowing that closure.

\subsection{Following a discarded subvariety}

Over a number field the induction has a different form. Let $W$ be one of the discarded integral subvarieties defined over the input field. If it meets $U$, so does each of its geometric components. On a marked resolution, for some rational $a>c$ there is a section of a multiple of
\[
 K_V+\Delta-a f^*H.
\]
Away from its zeros, expressing products of sections by homogeneous polynomials gives a computable lower bound for the log canonical height. Choosing the tolerance $a-c$ in \VV\ leaves the desired $c$. A proper closed subset remains, and we start again on its image. Working over the input field even when $W$ splits geometrically keeps the discriminant and the degree bound unchanged. This proves \Cref{thm:height} in \Cref{sec:heights}.

\begin{proof}[Proof of \Cref{thm:list} from the reductions]
Use the original-base test of \Cref{lem:extend} whenever a generic candidate is available. A zero-dimensional input is immediate by finite algebra. In transcendence degree zero apply \Cref{prop:nflist}. Otherwise \Cref{lem:total} constructs the pair $(Z,B)$ and the common open of $C$. By \Cref{prop:fibre} all requested points outside $P$ have values in one recursively computable list over a field of smaller transcendence degree. By \Cref{lem:recover} each value yields at most one candidate. For the remaining points \Cref{prop:inside} gives finitely many calls in smaller dimension at the same transcendence degree. These are the only recursive calls. Induction on the pair in \Cref{fig:recur} proves termination and completeness. Exact checks at each return prove soundness.
\end{proof}

\subsection{Solving a curve after bounding the base}

The surface algorithm can afford to discard more. One application of \VV\ on a resolution of a log general type surface puts all solutions of unbounded height on a computable union of curves. For a nonspecial surface with smaller log Kodaira dimension we instead find a map to a curve with positive orbifold degree. At a good prime, a positive intersection multiplicity with a marked base point is at least the minimum $m$ of the multiplicities in its fibre. Truncated counting therefore costs at most $1/m$ of the full count. The remaining fraction $1-1/m$ is exactly the coefficient in the orbifold canonical divisor. This leaves a positive amount of ample height, hence a finite list of possible fibres.

Now normalize each curve and mark the preimages of the boundary. A positive log canonical degree puts us back in the finite-list problem. Otherwise the possibilities are those of \Cref{tab:types}. For example, two geometric punctures need not split. With a rational point the correct group in the nonsplit case is a norm-one torus. Restriction to that group changes the rank in the counting formula.

\begin{table}[htbp]
\centering\small
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
Open normalization & Parameters before finite deletions & Order if infinite\\
\midrule
$\PP^1$ & Projective parameters in finitely many simultaneous local residue classes & $T^{2d/e}$\\[3pt]
$\A^1$ & Translates of fractional ideals of $\OO_{K,S}$ & $T^{d/e}(\log T)^{s-1}$\\[3pt]
One-dimensional torus & Cosets of finitely generated groups of units, with norm one if nonsplit & $(\log T)^r$\\[3pt]
Complete genus one & Cosets of subgroups of the Mordell--Weil group after choosing an origin & $(\log T)^{r/2}$\\
\bottomrule
\end{tabularx}
\caption{Infinite branches in \Cref{thm:surface}. We use $d=[K:\Q]$, image degree $e$, parameter rank $r$, and $s=\#S$ for the normalization $\OO_{K,S}$ of the input ring, including archimedean places. Auxiliary bad primes do not enter $s$. The projective point problem uses the first and fourth rows. Affine targets use the middle two.}\label{tab:types}
\end{table}

The local conditions must be imposed before deleting ordinary points to make the parametrizations disjoint. Deleting even a single intersection point prematurely can turn a complete curve into a punctured one, changing the integral problem. Instead we use a finite morphism from the whole open normalization, pull back compact open sets at bad places and only then remove the duplicate parameters.

\begin{proof}[Proof of \Cref{thm:surface} from the reductions]
For a pair of log general type apply \Cref{prop:residual}. In the other case \Cref{thm:special,prop:orb} put all solutions on an explicit closed subset of dimension at most one. Apply \Cref{prop:curves} to that subset, adjoining any isolated solutions already found. Each infinite branch is dense on its curve, and the finite branches are listed. Thus we can compute the closure and decide emptiness and finiteness. By \Cref{prop:count} the lexicographically largest pair of exponents among the infinite branches gives the asserted order. A complete positive-dimensional curve has only constant maps to affine space, excluding the complete branches in the affine case.
\end{proof}

\paragraph{Reading guide.}
\Cref{sec:models,sec:heights,sec:recovery} contain the general algorithm. Readers interested only in fixed-field surfaces can pass from \Cref{sec:heights} to \Cref{sec:curves,sec:count}. The geometric recognition and the finite fibre reduction are in \Cref{sec:special,sec:orb}. We return to variation of fields and primes in \Cref{sec:affine,sec:density}. The appendices supply descent, counting and geometric details.

\section{Presentations and the original base}\label{sec:models}

We first describe the finite data used in the algorithms. The main point of this section is a test that accepts exactly the generic points extending over the original ring. We will use it after changing fields, taking closures and inverting elements. None of these operations is required to preserve the set of sections in both directions.

\subsection{Finite computations}

Present a field by a transcendence basis over $\Q$ and a primitive element for a finite extension of the rational function field. Field embeddings are given on generators. A finitely generated domain comes with generators and relations and the indicated identification of its fraction field. Schemes are given by equations on finitely many affine charts with the gluing maps on finite principal covers of overlaps. We use such covers also for morphisms, line bundles and sections. A projective embedding is part of projective input. The geometric and model assumptions on inputs are promises.

We use polynomial factorization over these fields, ideal operations by Gr\"obner bases over a field and over $\Z$, and elimination. Here are details about the use of searches when no degree bound has been specified.
\begin{itemize}
\item Finite algebraic extensions can be enumerated by monic polynomials and incorporated in the same presentation. By eliminating variables one computes the relations, images and dimensions for finitely many given functions. To present a $\Z$-subalgebra of a field in this way, clear the primitive polynomial over $\Z[\mathbf u]$ for a transcendence basis $\mathbf u$ and take its primitive part. Gauss's lemma gives the kernel for the primitive element. Localize to express the given functions, using auxiliary inverse variables, and eliminate everything except the generators. This computes the kernel over $\Z$, including content conditions.
\item We can enumerate maps and finite affine refinements and verify identities on a cover by ideal membership after localization. A proposed projective resolution is verified by smoothness, the inverse over dense opens and the equations of the graph. For a marked resolution, verify the reduced inverse boundary and smooth transverse intersections after splitting the components. Existence follows from resolution and principalization in characteristic zero \cite[Theorem 1.1.11]{Tem}, see also \cite[Theorems 1.6 and 1.10]{BM}. Projectivity over a quasi-projective variety can be certified by a closed embedding in a relative projective space.
\item For projective data, section spaces are finite linear computations. For example, present a coherent sheaf by a graded module, take a graded free resolution in the ambient projective space and use the cohomology of the twists of the structure sheaf. Equivalently for a line bundle, embed it in a sum of sufficiently positive twists by generators of a twist of its dual. Present the quotient inside another sum of twists when locally free, and take the kernel on global sections. One may choose the generating tuples by enumeration, testing the common zero scheme. In the latter construction the first embedding is a subbundle, so the quotient is locally free. Hilbert polynomials give degrees and intersection numbers by taking differences. For curves we give a direct basis computation in \Cref{lem:recover}.
\end{itemize}

A geometric construction over an algebraic closure uses only finitely many algebraic coefficients in a successful search. If existence is first obtained over $\C$, the finite equations and open conditions can be spread over an algebra of finite type over the algebraic closure of the input field. Take a closed point after shrinking. We explain below which conditions are needed, in particular for fibrations. For descent of a Galois-stable reduced closed subset of projective space, compute the degree pieces of its homogeneous ideal through a generating degree. Reduced row echelon bases are fixed by conjugacy. This also works in affine charts.

\paragraph{Spreading specified data.}
For a finite presentation over a domain, an equality on the generic fibre in an affine coordinate ring becomes an equality after inverting one nonzero element of the base. Include the coefficients of ideal membership proofs, the identities witnessing that opens cover, and both compositions for an isomorphism. For equalities of supports use both radical inclusions, witnessed by powers. For a finite morphism spread a finite affine description over target charts, including monic equations and comparison maps with the actual source. One may search over localizations and certificates together. Over rings of integers this gives a finite computable list of excluded places. Over a curve we shrink to an explicitly given nonempty open. In \Cref{sec:recovery} we will need only one suitable closed fibre. We can test that fibre individually.

\subsection{Extension without normality}

Let $x\in\M_F(F)$ and write $\Spec A_i$ for the model charts whose generic fibres contain $x$. If $z_{ij}\in F$ are the images of finite sets of $R$-algebra generators of $A_i$, put
\[
 I_i=\bigcap_j\{d\in R:d z_{ij}\in R\}.
\]
For $z_{ij}=a/b$ the corresponding ideal is $(bR:a)$.

\begin{lemma}[Whole-base test]\label{lem:extend}
The point $x$ extends to a section if and only if $\sum_i I_i=R$. In that case there is exactly one extension, and it is computable.
\end{lemma}
\begin{proof}
At $\mathfrak p\in\Spec R$ all the $z_{ij}$ belong to $R_{\mathfrak p}$ exactly when there is a common denominator outside $\mathfrak p$. This gives the open $\Spec R\setminus V(I_i)$. On each principal open coming from a nonzero ideal generator we have formulas satisfying the relations, since they do so in $F$ and the localization injects into $F$. On intersections any two maps agree by separatedness and schematic density of the generic point. Conversely every extension lands locally in some such chart, since every nonempty open of the base contains the generic point. Thus the opens must cover. The ideal test expresses exactly this condition, and their formulas yield the section.
\end{proof}

For example, over $R=\Z[u]$ the point $[2:u]$ of the projective line over $\Q(u)$ extends at every height-one prime. Its two ideals are $(2)$ and $(u)$, whose sum misses the point $(2,u)$ in the open cover. The map fails to extend even though the target is proper and the base normal.

Finally, changing the marked resolution used in \eqref{eq:locus} does not change log plurigenera. On a common resolution use the reduced inverse boundary. Along a prime divisor, logarithmic differentials of pullbacks of local boundary parameters have at most a logarithmic pole. Only one copy of the differential of a local uniformizer divided by that uniformizer survives in a wedge. This gives pullback of log pluricanonical sections. In the reverse direction push across the isomorphism in codimension one on the smooth lower model and extend over codimension two. We use the same argument for proper birational modifications of smooth open varieties, keeping exceptional divisors over the interior inside the open.

\section{Computing the height constant}\label{sec:heights}

We first work on one integral variety over a number field. We keep this field fixed throughout the descent. Two comparisons require explicit errors, one for heights and one for truncated contacts. We then use the same calculation in two ways, following all discarded components for the intrinsic open and stopping after one step for a surface.

\subsection{The geometric and arithmetic inequalities}

The part of \GG\ used numerically is a positive rational $b$ for a pair of log general type and an ample $H$. Over any algebraically closed extension, for every morphism $f:V\to X$ from a smooth integral projective variety generically finite onto a positive-dimensional image meeting $U$, and any reduced simple normal crossings divisor $\Delta$ containing the inverse boundary, it gives
\begin{equation}\label{eq:geometric}
 K_V+\Delta-b f^*H\quad\text{pseudoeffective}.
\end{equation}
Thus $b\le\tau$. For a nonconstant curve map meeting $U$, the smallest marking gives
\begin{equation}\label{eq:curve}
 b\deg f^*H\le 2g(V)-2+\# f^{-1}(D),
\end{equation}
where points are counted geometrically. These are \cite[(1.2)--(1.3)]{HJ}. In particular the coefficient used later on a total space belongs to that space and its chosen polarization.

We use the projective case of OpenAI \cite[Theorem A and \S1.1]{V}, denoted by \VV. Given smooth projective integral $V/K$, reduced geometric normal crossings $\Delta$, a big bundle $A$, presentations of $h_{K_V+\Delta}$ and $h_A$, model data with finite exclusions, an integer $r\ge1$ and rational $\eps>0$, it computes a proper closed $K$-subset $Z$ containing $\Delta$ and an integer $C_V$ such that
\begin{equation}\label{eq:V}
 h_{K_V+\Delta}(y)\le d(K(y))+N^{(1)}_S(\Delta,y)+\eps h_A(y)+C_V
\end{equation}
for all $y\in(V\setminus Z)(\bar K)$ with $[K(y):K]\le r$. Geometric integrality is unnecessary here. We require the effective assertion with these height presentations. A bounded but unspecified error would not give our lists.

\subsection{A comparison from a single section}

For a tuple generating a line bundle we take the height of the corresponding projective coordinates. Locally we use the maximum absolute coordinate. At finite places the absolute value of a uniformizer is the reciprocal residue cardinality, and complex absolute values are squared. We sum logarithms and divide by the absolute field degree. Product tuples add heights exactly. Difference presentations subtract them.

\begin{lemma}[Section comparison]\label{lem:compare}
Suppose $P,Q$ on a projective variety have generating tuples and the first tuple defines a closed immersion. From a section $\sigma$ of $P-Q$ one can compute a rational $B\ge0$ such that $h_P-h_Q\ge-B$ wherever $\sigma\ne0$.
\end{lemma}
\begin{proof}
Let $v_j$ be the generators for $Q$. For $t\ge1$ multiply each monomial of degree $t$ in the $v_j$ by $\sigma^t$. These sections of $tP$ are restrictions of degree-$t$ homogeneous polynomials in the first tuple for all sufficiently large $t$, by Serre vanishing for the ideal sheaf of the embedding. Search for $t$ and expressions by linear algebra. When $\sigma\ne0$ the resulting image has height $t h_Q$. Its height is at most $t h_P+h(\mathbf c)+\log N$, where $\mathbf c$ is the combined coefficient vector and $N$ bounds the number of terms per polynomial. At a nonarchimedean place this follows from the maximum norm. At an archimedean place the extra factor is $N$ before applying the local exponent. Take any rational upper bound on $(h(\mathbf c)+\log N)/t$. Such bounds use ideal factorization and upper bounds for the absolute values of algebraic numbers. If the variety or nonvanishing locus is empty the comparison is vacuous.
\end{proof}

Consider an integral closed $W\subset X$ meeting $U$, of positive dimension and defined over $K$. Resolve it over $K$, writing $f:V\to W\hookrightarrow X$, $J=K_V+\Delta$. Given $0<c<\tau$ rational, search for
\begin{equation}\label{eq:section}
 a\in\Q,\quad a>c,\qquad m\ge1,\quad ma\in\Z,\qquad
 0\ne\sigma\in H^0(V,mJ-ma f^*H).
\end{equation}
For existence, choose $c<a<\tau$. Smoothness separates the components of $V_{\bar K}$, which are conjugate. They resolve the geometric components of $W$, each meeting $U$ by conjugacy. On each, $f^*H$ is big. Subtracting a slightly larger multiple of $f^*H$ from $J$ still leaves a pseudoeffective class, so $J-a f^*H$ is big. A common divisible multiple admits sections. Global sections commute with field extension, and a nonzero $K$-section vanishes identically on no geometric component by transitivity. This proves termination of a simultaneous search through the pairs $(a,m)$. A successful certificate needs only $a>c$. With $c=b/2$ we may prescribe $a=3b/4$.

Write $H=P_0-Q_0$ in the supplied presentation. Choose a very ample $B_0$ and $\ell$ with $G_0=J+\ell B_0$ very ample, using embedding tuples. Define $h_J=h_{G_0}-\ell h_{B_0}$. The bundles
\[
 P=mG_0+ma f^*Q_0,\qquad Q=m\ell B_0+ma f^*P_0
\]
have product tuples, the first an embedding by the Veronese and Segre constructions. Applying \Cref{lem:compare} to \eqref{eq:section} gives, off the zero set,
\begin{equation}\label{eq:lower}
 h_J(y)\ge a h_H(f(y))-B/m .
\end{equation}
The same proof applies to any given certificate \eqref{eq:section}, irrespective of how it was found.

\subsection{Contact comparison and descent}

\begin{lemma}\label{lem:bad}
For $x$ outside $D$ in an open of $W$ over which $f$ is an isomorphism, put $x=f(y)$ and $L=K(x)=K(y)$. For the specified proper model of $X$ and a chosen projective model of $V$, one can compute a finite set $S'$ of places of $K$ such that the two truncated counts differ in absolute value by at most
\begin{equation}\label{eq:bad}
 B_{\rm bad}=\frac1{[K:\Q]}\sum_{v\in S',\,v\ {\rm finite}}\log\#\kappa(v).
\end{equation}
This bound is independent of $L$.
\end{lemma}
\begin{proof}
Include all exclusions and spread $f$ as a morphism with the equality of supports of the inverse boundary and the model marking on $V$. By the finite certificates in \Cref{sec:models}, this is possible after further enlarging $S'$. At every other place the extension of $y$ over the valuation ring maps to the extension of $x$ by properness and separatedness. The contact indicators coincide even if the reductions leave the isomorphism open. Over a remaining $v$ use
\[
 \sum_{w\mid v}\log\#\kappa(w)
 =\sum_{w\mid v}[\kappa(w):\kappa(v)]\log\#\kappa(v)
 \le [L:K]\log\#\kappa(v).
\]
The bound follows by division. This calculation uses truncation even for wildly ramified extensions.
\end{proof}

\begin{proof}[Proof of \Cref{thm:height}]
Start at $W=X$. Use \eqref{eq:V} with $A=f^*H$, height $h_H\circ f$, tolerance $a-c$ and the original $r$. On the isomorphism open remove also $f(Z\cup V(\sigma))$, where $V(\sigma)$ denotes the zero scheme. Combining \eqref{eq:lower} and \Cref{lem:bad} gives \eqref{eq:target} with any rational upper bound for $C_V+B/m+B_{\rm bad}$. The residue field is unchanged on this open, including for points whose degrees are strictly smaller than $r$.

The complement in $W$ is a proper closed set by properness and dimension. Recur on each of its $K$-irreducible components meeting $U$, keeping $c$ fixed. In dimension zero compute all geometric points, taking a rational upper bound on $c h_H$ there since the other terms are nonnegative. The finite tree has strictly decreasing dimensions. Take the maximum of its bounds and $1$.
\end{proof}

\subsection{Finite lists and stopping after one step}

\begin{proposition}\label{prop:nflist}
The lists in \Cref{thm:list} are computable over a number field.
\end{proposition}
\begin{proof}
Replace the field of definition by the requested field, called $K$ here. In dimension zero use finite algebra and, for sections, \Cref{lem:extend}. In positive dimension use an embedding height and $r=1$. In the point problem choose the empty model boundary. In the section problem choose $S$ containing the denominator primes of generators of $R$. Spread the specified identification to an isomorphism between $\M_{\OO_{K,S}}$ and the boundary complement of a projective model, enlarging $S$ by a finite computable amount. Thus every desired point has zero count. Vertical components in any preliminary boundary can be removed by excluding their images. By \Cref{thm:height} we have an explicit logarithmic height bound $B_1\ge0$.

In a chart with a nonzero coordinate, each ratio has absolute degree $j\le [K:\Q]$ and height at most $B_1$. Its primitive minimal polynomial has coefficients of absolute value at most $2^j\exp(jB_1)$, by the formula for the Mahler measure and the elementary symmetric functions. Enumerate with an integer upper bound, factor over $K$, and test coordinate tuples for membership in $U$ and, when required, by \Cref{lem:extend}. Extra candidates of larger height cause no error. No equality test on real logarithms is involved.
\end{proof}

\begin{proposition}[One-step reduction]\label{prop:residual}
On a positive-dimensional projective pair of log general type over a number field one can list all solutions off a computable proper closed subset of $X$. Here solutions are the entire point or section problem on $Y$, with the point problem allowed for $D=\varnothing$.
\end{proposition}
\begin{proof}
Take $W=X$ and an embedding height. Bigness gives a nonzero section of $mJ-f^*H$ for some $m>0$ by Kodaira's lemma, or by multiplying a big decomposition until its ample part absorbs $f^*H$. Search in increasing $m$. Use $a=1/m$, $c=1/(2m)$ and the single application of \eqref{eq:V} and \Cref{lem:bad} in the preceding proof. Output the discarded set including $D$, and enumerate outside it exactly as in \Cref{prop:nflist}. No computation of $E(X,D)$ has entered the argument.
\end{proof}

\section{One closed fibre and all its possible lifts}\label{sec:recovery}

We now prove the recursive reductions used in \Cref{sec:overview}. The construction of the marked total space and the large degree specialization follow \cite[Lemmas 16.1 and 16.2]{V}. We need a computable inverse on possible values and a separate recursion for sections contained in the exceptional set. The recursion uses \GG\ on each total space and \VV\ at the number field leaves.

\subsection{A model over a curve}

By base change in \GG\ we may work over the requested $F$ from the outset. Put $e=\trdeg_{\Q} F>0$ and $n=\dim X>0$. Write $F=k(C)$ for a smooth projective geometrically integral curve over a finitely generated field $k$ of transcendence degree $e-1$. Indeed, choose a transcendence basis $u_1,\dots,u_e$ and set $k_0=\Q(u_1,\dots,u_{e-1})$. Normalize the $u_e$-line, completed to $\PP^1_{k_0}$, in $F$. The global functions are the relative algebraic closure $k$ of $k_0$ in $F$, finite over $k_0$. Over $k$ the normal curve is smooth and geometrically integral by regularity of the function field extension. One may also enumerate $k$, the curve, and mutually inverse field maps, testing geometric integrality and the identities on generators.

Embed $X\subset\PP^N_F$ and take its closure $Z\subset C\times\PP^N_k$ with projection $\pi$. Let $D_Z$ be the closure of $D$. The integral $Z$ is flat over $C$ by torsion-freeness over the local discrete valuation rings. After extending the constants to $\bar k$ its generic fibre is integral and schematically dense by flatness, so $Z$ is geometrically integral. Every point in $X(F)$ extends uniquely to a section $s:C\to Z$ by properness and regularity of the base curve. Such a section is a nonconstant map into $Z$ even for a constant point in the second factor.

\begin{lemma}[A common open]\label{lem:total}
One can choose a reduced effective divisor $J_C$ on $C$ such that
\[
 B=D_Z\cup\pi^{-1}(\Supp J_C)
\]
makes $(Z,B)$ of log general type. Put $E_*=E(Z,B)$ and $P=E_*|_X$ with reduced structures. Then $P\subsetneq X$. One can compute a nonempty open $C^0\subset C$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item every section arising from a requested point or original ring section avoids $B$ on $C^0$,
\item in the ring problem there is a map $C^0\to\Spec R$ and an explicit isomorphism $\M\times_R C^0\simeq (Z\setminus B)|_{C^0}$ inducing the given one.
\end{enumerate}
\end{lemma}
\begin{proof}
Resolve $g:W\to Z$ with $\Gamma=(g^{-1}D_Z)_{\rm red}$ simple normal crossings. Write $p=\pi g$. On the generic fibre $K_W+\Gamma$ restricts, up to the trivial factor from the base, to a big log canonical bundle. For a very ample $A$ on $W$ there is $m>0$ such that
\[
 p_*\OO_W(m(K_W+\Gamma)-A)
\]
has positive generic rank. Tensor this sheaf by the $m$-th power of a sufficiently positive bundle on $C$ to obtain a nonzero global section. Choose $J_C$ in the underlying linear system on $C$ reduced and supported where $p$ and every dominating boundary stratum are smooth, avoiding the vertical strata. This is possible by generic smoothness and Bertini over the infinite field $k$. The divisor $\Gamma+p^*J_C$ is reduced with simple normal crossings. By the projection formula a multiple of $K_W+\Gamma+p^*J_C$ minus $A$ has a nonzero section. Enumerating $J_C,m$ and these certificates terminates. In particular we need not mark any singular fibre in this step.

Compute $E_*$ by \GG. Its restriction is proper since it misses the generic point of $Z$. Remove $\Supp J_C$ from the base. For points with $D=\varnothing$ this suffices. In the section problem discard the poles of all ring generators on $C$, then spread both directions of the given isomorphism over the remaining curve. A section over $R$ now pulls back to a map avoiding $B$ on $C^0$ and agrees there with $s$ by separatedness. All the shrinkings are independent of the point.
\end{proof}

\subsection{Choosing the residue field}

Choose for $H_*$ the Segre polarization on $Z$ from a very ample class on $C$ and the stated $\PP^N$. Let $b_*>0$ be the output of \GG\ for this polarization. For a requested $x\notin P$ the associated section meets $Z\setminus E_*$. By \eqref{eq:curve} a common integer bound on $\deg s^*H_*$ is
\begin{equation}\label{eq:M}
 M=\max\left\{1,\left\lceil
 \frac{2g(C)-2+\#(C\setminus C^0)(\bar k)}{b_*}
 \right\rceil\right\}.
\end{equation}
This also bounds the degree from $\PP^N$ alone. Fix equations of $E_*$ on $Z$ of degrees at most $a\ge1$, using $1$ for the empty set. At least one pulls back to a nonzero section, so at most $aM$ distinct geometric points map into $E_*$.

Choose an effective $k$-divisor $A_0$ of degree
\[
 l\ge\max\{M+g(C),2g(C)-1\}
\]
by taking multiples of a hyperplane section. Find a closed point $t\in C^0$ whose fibre is geometrically integral and meets $Z\setminus E_*$, with
\begin{equation}\label{eq:large}
 k'=\kappa(t),\qquad [k':k]>\max\{aM,2l\}.
\end{equation}
These two geometric conditions hold over a dense open by geometric integrality of the generic fibre, openness of geometric integrality for flat projective families and constructibility of the image of $Z\setminus E_*$. We only need existence of this open. A finite map $C\to\PP^1_k$ and primitive roots of unity of prime order $p$ suffice. Their degrees over $k$ are at least $(p-1)/[k:k_0]$ since $k_0$ is purely transcendental. For increasing primes examine closed points in the preimages, discarding those outside $C^0$ or failing the degree test. At each remaining point test geometric integrality by absolute decomposition and reducedness, and test noncontainment in $E_*$ by ideal operations. Stop at the first success. The complement of the good open has finite image in $\PP^1$, so this search terminates. The degree condition excludes $\Supp A_0$ as well.

\begin{proposition}[One recursive list]\label{prop:fibre}
For all requested $x\notin P$, the values $s(t)$ occur in a single instance of \Cref{thm:list} over $k'$, of transcendence degree $e-1$.
\end{proposition}
\begin{proof}
If $s(t)$ belonged to $E_*$, so would the values at all $[k':k]$ distinct geometric conjugates of $t$. This contradicts \eqref{eq:large}. Set $B_t=(B\cap Z_t)_{\rm red}$. A geometric subvariety of the fibre is also a subvariety of the total space after extending constants, with the same inverse boundary on its resolution. Thus
\[
 E(Z_t,B_t)\subseteq E_*\cap Z_t.
\]
The fibre is geometrically integral and meets the complementary open, so the pair is of log general type. For the point problem $B_t$ is empty.

For the section problem use the map $R\to k'$ induced by $t$, which may have a kernel. Adjoin to its image finitely many field generators of $k'/\Q$ as ring generators to get $R'\subset k'$ with fraction field $k'$. Compute relations as in \Cref{sec:models}. Use $\M\times_R R'$ with the identification at $t$ given by \Cref{lem:total}. Every original section induces an $R'$-section. The recursive list may contain extra values, which we test after reconstruction.
\end{proof}

\subsection{Inverting evaluation}

\begin{lemma}\label{lem:recover}
Given $z\in Z_t(k')$, one can compute a list of at most one candidate containing every generic point of a section through $z$ of second-factor degree at most $M$.
\end{lemma}
\begin{proof}
Let $z_j\ne0$ in the second factor. Write $\mathcal L(A_0)=H^0(C,\OO_C(A_0))$ as a space of rational functions. For a possible lift the ratio $f_i=s_i/s_j$ is regular at $t$, with pole divisor $D_i$ of degree at most $M$, bounded by the zero divisor of the $j$-th coordinate section. Take $D_i=0$ for the zero function. Riemann--Roch gives
\[
 \dim_k\mathcal L(A_0-D_i)\ge l-M+1-g(C)\ge1.
\]
Thus there are $d_i\ne0$ and $h_i=d_i f_i$ in $\mathcal L(A_0)$. Solve over $k$ in two copies of this space the equation
\begin{equation}\label{eq:linear}
 h_i(t)=(z_i/z_j)d_i(t)\qquad\text{in }k'.
\end{equation}
No nonzero member of $\mathcal L(A_0)$ vanishes at $t$ by its degree. Every nonzero solution therefore has nonzero denominator. The cross difference for any two solutions lies in $\mathcal L(2A_0)$ and vanishes at $t$. By the strict inequality in \eqref{eq:large} it is zero. This includes $z_i=0$, when $h_i=0$.

For an explicit basis enumerate functions of $F$, checking the divisor bound by zeros and poles on the smooth curve. Expand in a basis over $k(u_e)$ and clear denominators to test $k$-linear independence by polynomial coefficients. Stop at $l+1-g(C)$ independent functions, the dimension by Riemann--Roch. Evaluation uses the local ring at $t$, or a chart representation with denominator nonzero there found by enumeration. Expand in a $k$-basis of $k'$. If a system has trivial kernel, reject the value. Otherwise take the unique quotients and the coordinate $1$ in position $j$.
\end{proof}

For each candidate verify the equations of $X$, membership in $U\setminus P$, and evaluation. For sections apply \Cref{lem:extend} over $R$. These tests suffice even if a spurious value had led to ratios violating the degree budget, since every accepted generic point already satisfies the original problem.

\subsection{Sections in the exceptional part of the total space}

\begin{proposition}\label{prop:inside}
The requested points in $P\cap U$ are recovered by finitely many calls at the same transcendence degree and strictly smaller target dimension.
\end{proposition}
\begin{proof}
Split $P$ into geometric components. Ignore those contained in $E(X,D)$. For each remaining $W$ choose a finite field of definition $F_1/F$. With $D_W=(D\cap W)_{\rm red}$, the pair is of log general type and
\[
 E(W,D_W)\subseteq W\cap E(X,D).
\]
Both statements follow by testing the same marked resolutions in \eqref{eq:locus}. Use the point recursion if there is no model condition.

Otherwise adjoin generators for $F_1/F$ to $R$ to get $R_1\subset F_1$. Take the schematic closure of $W\setminus D_W$ in $\M\times_R R_1$. On an affine chart present the generic ideal in polynomial coordinates including the chart relations. Invert a common nonzero denominator for a monic Gr\"obner basis and its reductions. Over this localization the standard monomials give a free module, so the ideal is already contracted from the fraction field. Contract to the chart by saturating by that denominator. This construction glues and gives a separated finite type input. Any original section whose generic point belongs to $W$ factors through this closure after base change, since its base is integral.

Recurse on $W$, treating dimension zero by finite algebra and \Cref{lem:extend}. Use the coordinates of the original embedding $X\subset\PP^N_F$. Divide by a nonzero coordinate and expand each ratio in a basis of $F_1/F$ beginning with $1$. All coefficients except the first must vanish. Check the original open and original extension condition, and remove duplicates. This admits exactly the required points, including any point lying on several conjugate components. Properness of $P\subsetneq X$ gives the strict dimension decrease.
\end{proof}

\subsection{Completion of the list algorithm}

\listthm*

\begin{proof}
To make the stopping rule explicit, first use \GG\ to determine the open after extending scalars to $F$. In dimension zero use finite algebra, and over number fields use \Cref{prop:nflist}. Otherwise take the union of two finite lists. For the first, call the algorithm on the fibre in \Cref{prop:fibre} and retain the tested inverses of \eqref{eq:linear}. For the second, call it on each retained component of $P$ and descend as in \Cref{prop:inside}. These branches exhaust the cases for a point of $U$ and decrease the ordered pair of \Cref{fig:recur}. Test equality of the finitely many resulting projective points by cross multiplication. In case \textup{(ii)} retain the local formulas given by \Cref{lem:extend}, which also shows that equal generic points cannot give different sections.
\end{proof}

\section{Recovering every point on a finite union of curves}\label{sec:curves}

Fix a number field $K$. At this stage we may have enlarged the set of allowed primes several times. It would change the answer to impose only the resulting integrality conditions. We recover the original ring by a finite gluing test and then compute the inverse images of the remaining local conditions on each normalization.

\begin{proposition}\label{prop:curves}
Let $W\subset X$ be a computable reduced closed subset of dimension at most one for a projective pair over $K$. Consider the solutions in $W\cap Y$ for the section problem or, with $D=\varnothing$, the point problem. There is an exact finite description as in \Cref{tab:types}. Each piece is either explicitly finite or known to be infinite.
\end{proposition}

\begin{proof}[Reduction to individual branches]
Compute the geometric components. Collect the zero-dimensional components, intersections of distinct curves and singular points of the reduced curves. List the $K$-points of this finite set, keeping only those in $Y$ and testing \Cref{lem:extend} if needed. A geometric component not defined over $K$ contributes no other $K$-points since they also lie on a distinct conjugate. A $K$-rational singular point need not lift to the normalization, which is why we performed this step first.

For a remaining geometrically integral $K$-curve $C\not\subset D$ let $\nu:\bar C\to C$ be the normalization, $P=(\nu^{-1}D)_{\rm red}$, $C^\circ=\bar C\setminus P$, $g=g(\bar C)$ and $t=\#P(\bar K)$. The map
\begin{equation}\label{eq:finite}
 u:C^\circ\longrightarrow Y
\end{equation}
is finite, by restricting the finite map to $X$ over $Y$. If $2g-2+t>0$, take as an integral model the closure of $C\cap Y$ in $\M$ and apply \Cref{prop:residual} to the pair $(C,C\cap D)$. A section with generic point on the curve factors through this closure by integrality of the base. The residual set is finite, so its rational points can be tested individually. For the point problem use the same reduction without a model.

In all other cases $(g,t)$ is $(0,0),(0,1),(0,2)$ or $(1,0)$. We prove below that each yields the corresponding parameters of \Cref{tab:types}. Finally delete the inverse images of the finite set already treated, retaining the finite list separately. The normalization is one-to-one on the remaining part of each branch. This proves the proposition once we establish the four computations.
\end{proof}

\subsection{Descent to a possibly nonnormal order}

Write $R=\Z[a_1,\ldots,a_h]$ and let $S$ consist of the archimedean places and exactly those finite places where some $a_i$ has negative valuation. Then the normalization of $R$ is
\[
 R^\nu=\OO_K R=\OO_{K,S}.
\]
Indeed, if $v_{\mathfrak p}(a_i)<0$ then $\OO_K+a_i\OO_K$ contains $\mathfrak p^{-1}$ by the valuations of these fractional ideals. Products account for all allowed denominators. The reverse containment follows from the generators, and $\OO_K R$ is normal and finite over $R$. Using an integral basis of $\OO_K$ and its expressions in $\Frac R$, choose $0\ne c\in R$ such that $I=cR^\nu\subset R$. We have a square of rings expressed by
\begin{equation}\label{eq:conductor}
 R=R^\nu\times_{R^\nu/I}(R/I).
\end{equation}
Both quotients are finite and computable, with $R/I$ the subring generated by the images of the $a_i$ and $1$. For $I=R^\nu$ there is no gluing condition.

\begin{lemma}\label{lem:glue}
A section over $R^\nu$ descends to $R$ exactly when its reduction in $\M(R^\nu/I)$ is the image of an element of $\M(R/I)$. This gives a finite union of simultaneous residue conditions.
\end{lemma}
\begin{proof}
Necessity follows by restriction. For sufficiency localize \eqref{eq:conductor} at a maximal ideal $\mathfrak m$ containing $I$. The upper ring $R^\nu\otimes_R R_{\mathfrak m}$ is finite semilocal, with all closed points over $\mathfrak m$. Their images lie in a single affine chart containing the image of the closed point under the specified lower reduction. The preimage of the chart contains every closed point of the semilocal spectrum, hence the whole spectrum. Apply \eqref{eq:conductor} to the chart coordinates. This gives a section over $R_{\mathfrak m}$, spreading to a neighbourhood by finite presentation. Off $I$ the two rings agree, and all these sections glue by separatedness.

Over a finite local ring a map factors through a chart containing the image of its unique closed point. Thus one enumerates the maps over finite rings by decomposing into local factors, trying all chart coordinates, and identifying equal maps on overlaps. For each allowed reduction use the Chinese remainder decomposition of $R^\nu/I$. One must keep the tuples together. Taking the product of the separate projections could admit incompatible reductions.
\end{proof}

For example, in $R=\Z[2i]\subset\Z[i]$ take $I=2\Z[i]$. An integral parameter for the standard affine line over the normalization descends precisely when its residue comes from $\Z/2$. Even without a change of field or a new puncture, normalization alone can change the parameter set.

\subsection{Good primes and compact open conditions}\label{subsec:local}

Use the standard models below for the open normalizations, after deciding the existence of a rational point when necessary. Choose $S'\supseteq S$ containing the primes of $I$ and large enough that \eqref{eq:finite} spreads to a finite morphism from that model to $\M_{\OO_{K,S'}}$. Such a spread is computable by the certificates in \Cref{sec:models}. At $v\notin S'$ the image of a rational parameter extends over the valuation ring if and only if the parameter extends on the standard model. The reverse implication from image to parameter uses the valuative criterion for the finite morphism. This explains the use of the whole $C^\circ$ in \eqref{eq:finite}.

Fix a simultaneous residue tuple from \Cref{lem:glue}. At each $v\in S'\setminus S$ require that the image extend to $\OO_v$, the integers of $K_v$, with the specified reduction if one was prescribed. This is a compact open condition on $Y(K_v)$. On an affine chart it is a system of integral coordinate conditions and possibly fixed residues, compact by the closed equations in a finite product of copies of $\OO_v$ and open relative to the generic chart. Take the union over the finite chart cover. Its preimage on $C^\circ(K_v)$ is compact open as well. Indeed, over each affine generic chart use a finite algebra presentation. Each added generator satisfies a monic equation with bounded coefficients on the compact set. All roots are bounded, and the equations defining the inverse image are closed there.

Local lifting over the completions suffices. For a given $K$-point use a chart containing the reduction at $v$. Its coordinates lie in $K\cap\OO_v=(R^\nu)_{\mathfrak p_v}$, and hence extend near $\mathfrak p_v$. Separatedness gives a global section over $R^\nu$ and \Cref{lem:glue} tests its descent. This argument applies to nonproper and singular models.

\paragraph{Effective recognition of compact opens.}
The conditions just described are first-order conditions in local fields, with coefficients from the given embedded number field. We use decidability for $\Q_p$ in the valued-field language \cite{Pad}, and describe the reduction for a specified $v\mid p$. Choose an integral primitive element $\theta$ and an integer $a\in\OO_K$ that is zero modulo $v$ and one modulo every other prime over $p$. Quantify over monic irreducible factors of the minimal polynomial of $\theta$ over $\Q_p$, trying the finitely many degrees. In the field given by a factor, require the determinant of multiplication by $a$ to belong to $p\Z_p$. This selects exactly the factor for $v$, by the valuation of the norm. Operations in that field use vector coordinates. Integrality is equivalent to having integral characteristic polynomial for multiplication, and one may choose a uniformizer from $K$. This interprets all coefficients, integer rings and residue conditions.

Consequently one can test equality of an allowed set to any proposed finite union of basic opens below. Balls can use centres from a dense number field. Enumerate finite descriptions until equality holds. Compactness gives termination for a basis of compact open sets. For an elliptic curve we use an invariance test instead, so no density assumption on its rational points is needed.

\subsection{The three rational normalizations}

A smooth projective genus-zero curve has a plane conic model by the anticanonical system. Decide whether it has a $K$-point by Hasse--Minkowski, checking the real and bad finite places and using smooth reduction and Hensel elsewhere. When soluble, find a point by enumeration and project from it. If insoluble, there is no contribution beyond the points already handled.

\paragraph{No puncture.}
Use $\PP^1$ over the ring at the good places, imposing no conditions there. At each remaining place write the compact open as a finite union of classes of locally primitive projective coordinates modulo a power of the maximal ideal. These classes form a basis. For every nonempty choice at all places weak approximation gives infinitely many global parameters. Explicitly, fix representative pairs, impose both coordinate congruences by the Chinese remainder theorem and take all resulting integral pairs except $(0,0)$ up to common scaling. Every permitted parameter occurs. First scale it by an element of $K^\times$ approximating the desired scalars at these primes, then clear other denominators with an integer of $K$ congruent to one at the prescribed precisions. Global primitivity of the pair is unnecessary. With no integral input use the entire projective line.

\paragraph{One puncture.}
The puncture is rational. Move it to infinity and use the standard affine line. Each choice of local balls gives
\[
 z\in\OO_{K,S'},\qquad z\in b_v+\mathfrak p_v^{n_v}\OO_v\quad(v\in S'\setminus S),
 \qquad n_v\in\Z .
\]
Clear denominators and use the Chinese remainder theorem for fractional ideals. A nonempty result is exactly a translate of
$\prod_{v\in S'\setminus S}\mathfrak p_v^{n_v}\OO_{K,S}$.
It is infinite. We can refine finitely many such constraints at common precisions to remove overlaps.

\paragraph{Two punctures.}
For split punctures use $0,\infty$ and the multiplicative group. Otherwise the punctures are conjugate in a quadratic extension $L/K$ with involution $\iota$. Put a $K$-point at infinity and write the punctures as $\alpha,\alpha^\iota$. Then
\[
 u=\frac{z-\alpha}{z-\alpha^\iota},\qquad
 z=\frac{u\alpha^\iota-\alpha}{u-1}
\]
identifies $C^\circ$ over $K$ with the norm-one torus. The value $u=1$ corresponds to infinity. In the second case use the kernel of the norm on the restriction of scalars of the multiplicative group, enlarging $S'$ to contain the ramified places. This gives good-place groups
\[
 \OO_{K,S'}^\times\qquad\text{or}\qquad
 \ker(\Nm_{L/K}:\OO_{L,S'_L}^\times\to\OO_{K,S'}^\times).
\]
Here and below $S_L$ denotes the places above $S$. For clarity, the following direct algorithm suffices to present any of these unit groups. For a field $L_0$ with allowed places $T$, enumerate $T$-units by testing valuations. By Dirichlet's unit theorem for $T$-integers, their logarithmic vectors form a lattice of rank $\#T-1$ in the product-formula hyperplane. Find that many independent vectors by simultaneous enumeration and interval approximations to nonzero minors, using the empty list for rank zero. Subtract integral combinations to move any vector into the bounded fundamental parallelepiped of this sublattice. For the resulting unit the sum of positive coordinates divided by $[L_0:\Q]$ is its height. It is bounded above by the sum of the absolute coordinates of the chosen vectors divided by the same degree. Compute a rational upper bound, enumerate as in \Cref{prop:nflist}, and retain the units. Together with the original independent units these generate, including torsion. Enumerate relations to the known corank and recover the exact relation lattice by saturation and finite image enumeration as in \Cref{app:descent}. This last step is elementary group arithmetic and uses no finiteness hypothesis on torsors. Compute the norm on presentations by expressing the norms of the generators in the base units, by enumeration, and take the kernel by Smith normal form.

At each extra prime use valuations and unit residues at all places $w$ above it, with both coordinates in the split local algebra. Intersect these basic sets with the norm-one condition when applicable. For fixed uniformizers $\pi_w$ the map
\[
 u\longmapsto
 \left(v_w(u),\ \pi_w^{-v_w(u)}u\bmod\mathfrak p_w^{j_w}\right)_w
\]
is a homomorphism to a product of copies of $\Z$ and finite groups. Compute the preimage of each permitted tuple by Smith normal form. It is empty or a coset of the kernel. This kernel has finite index in the corresponding group with $S$ in place of $S'$, because the extra valuations vanish and the remaining constraints have finite image. Its rank, including the case of rank zero, is therefore known.

\subsection{Complete genus one}

The normalization is a torsor for its Jacobian $A$. If only curve equations are supplied, one can search for a smooth elliptic curve, an action and inverse data exhibiting
\[
 A\times\bar C\longrightarrow\bar C\times\bar C,\qquad
 (a,x)\longmapsto(a+x,x)
\]
as an isomorphism. Check the action laws and the compositions on finite charts. Existence follows from the Jacobian torsor description. Using \SSha, \Cref{lem:descent} decides solubility and computes generators and relations for $A(K)$ when needed. In the soluble case a base point identifies the normalization with $A$. A projective model imposes no good-place conditions.

For each extra $v$ find an open subgroup $U_v\subset A(K_v)$ under which the compact open constraint is invariant. Indeed a local parameter at the origin gives a basis of sufficiently small open subgroups. On a small neighbourhood the analytic group law is $z_1+z_2$ plus terms of order at least two, and inversion starts with $-z$. On sufficiently small balls the higher terms stay in the ball. A finite covering of the allowed set by cosets gives invariance under a common smaller subgroup. Enumerate shrinking algebraic coordinate neighbourhoods, testing the subgroup property and invariance by the local decision procedure. Equivalently use all ambient balls around the origin in a smooth affine chart with a parameter that is a coordinate, rescaling the other coordinates so that on small balls they are bounded by the parameter norm.

The group $A(K_v)$ is compact, so each quotient by $U_v$ is finite. Starting from the identity add and subtract the global generators, identifying two words when their difference belongs to every $U_v$. The search stops when every transition has a known endpoint. The representatives and transition differences give the image and the kernel on the generator lattice. Indeed the differences express every word modulo their span by the chosen representative of its endpoint. Keep the cosets whose representatives satisfy the constraints. This computes precisely the preimage of the permitted local classes in the global group, without a surjectivity assumption. Each nonempty class is a coset of a finite-index subgroup.

This completes \Cref{prop:curves}. In all four computations take the union over compatible tuples, refining to common congruences or subgroups if necessary. Membership of a given point and its possible finite normalization preimages is decidable. A rank-zero piece is finite and can be listed. Finite deletions do not change the infinitude of the other pieces.

\section{Growth and the smallest persistent exceptional set}\label{sec:count}

For a fixed input we count the parameters of bounded height on each curve. Allowing extension of the ground field and enlargement of the set of places asks which curves can ever contribute infinitely many points. This second question uses the geometric locus.

\subsection{Growth for fixed data}

\begin{proposition}\label{prop:count}
For each infinite piece produced in \Cref{prop:curves}, the order of growth with respect to the chosen projective height is exactly the corresponding entry in \Cref{tab:types}.
\end{proposition}
\begin{proof}
On a rational normalization the map to its image in projective space is given by forms of degree $e$, the image degree, without a common zero. Thus
\[
 \log\mathsf H(\nu(z))= e h(z)+O(1)
\]
by polynomial evaluation and the homogeneous Nullstellensatz, or \Cref{lem:compare} in both directions after tensoring the tuples by the same embedding. This remains valid after making a linear fractional change over a quadratic splitting field. We can therefore bound the count above and below using parameter height cutoffs that are constant multiples of $T^{1/e}$.

For $\PP^1(K)$ the count to height $B$ has order $B^{2d}$ by Schanuel \cite[p.~447, corollary to Theorem 3]{Sch}, in the absolute normalization of \cite[p.~1]{FW}. Any nonempty product of local opens imposes the same order. Indeed $\operatorname{PGL}_2(K)$ is dense in the finite product of the local groups by weak approximation for matrix entries. Translates of the product open cover the compact product of projective lines and a finite set of translates suffices. Moving back by one of these finitely many transformations increases logarithmic height by a bounded amount and has bounded multiplicity. This gives the lower bound, and the unrestricted count gives the upper bound.

For the affine line a translate of a fractional ideal is contained in and contains affine images of $\OO_{K,S}$ under invertible affine maps. Such maps change logarithmic height by a bounded amount. By \Cref{lem:lattice} the order for parameter height $B$ is $B^d(\log B)^{s-1}$.

In the torus case take the logarithms of normalized absolute values in the splitting field at the allowed places, including any primes needed for a coset representative. By the $S$-unit theorem the subgroup modulo torsion maps to a lattice of rank $r$ in its real span. The absolute logarithmic height is the sum of the positive parts divided by the field degree, hence half the sum of absolute values divided by that degree. The representative adds a fixed vector. Lattice points in a norm ball of radius comparable to $\log T$ have order $(\log T)^r$.

For a complete genus-one curve choose the origin as above. The pullback of the embedding bundle has positive degree. Its height and that of a symmetric ample bundle bound one another up to positive factors and bounded errors, since a sufficiently high multiple of either minus the other is ample. The latter height differs by a bounded term from the canonical height, a positive definite quadratic form on the real free part. A coset of rank $r$ therefore contributes order $(\log T)^{r/2}$. In all cases finitely many deleted parameters have no effect on the order.
\end{proof}

\subsection{Variation of the field and model}

Write $E^0=E(X,D)\cap Y$ for a surface pair of log general type. Over $\bar K$ its components are precisely the curves in $Y$ with $2g-2+t\le0$. Indeed the only positive-dimensional subvarieties to test apart from the surface are curves. By \GG\ the union is closed and proper, so these curves are finite in number.

\begin{proposition}\label{prop:minimum}
For $D=\varnothing$, $E^0$ is the least geometric closed subset of $Y$ outside which each finite extension has only finitely many rational points. For a fixed integral model the same assertion holds for sections after all finite extensions and all finite enlargements of the allowed places. One can compute a single extension and enlargement after which the positive-dimensional part of the closure of the solutions in $Y$ is exactly $E^0$, also after any further such changes. More precisely, for the integral input we compute $L/K$ and a finite set $T$ of places of $L$ such that for every finite $L'/L$ and finite $T'\supseteq T_{L'}$ this holds for the individual solution set of the given model under $R\to\OO_{L',T'}$. This requires no \SSha.
\end{proposition}
\begin{proof}
For the section assertion pass to the fixed model over $\OO_{K,S}=R^\nu$ and, if desired, first invert $c$ in \eqref{eq:conductor} so that $R[1/c]=R^\nu[1/c]$. Use only base changes of the given model. Exterior finiteness for every input follows from \Cref{thm:list}.

Split all the curves, normalizations and punctures over a finite extension. For the rational cases take the standard parameters, choosing an origin over a further extension as needed. Use infinitely many integers or the powers of $2$ on the open line or torus, and a projective line model for the complete case. For a complete genus-one curve choose a geometric point as origin. Find a nontorsion point over some finite extension as follows. Take a finite map to $\PP^1$ and choose points over distinct rational values. Their degrees are bounded, so only finitely many can be torsion by the canonical height comparison and Northcott finiteness. Torsion can be tested over each resulting number field by good reduction at two distinct residue characteristics. The prime-to-residue-characteristic part injects at each good prime, so the product of the two residue group orders annihilates the entire torsion subgroup. Take all multiples of a nontorsion point.

Form the compositum and enlarge the place set once so that $2$ is invertible and the parameter maps spread to the given model, using proper models for complete sources. These data give infinitely many points on each curve simultaneously, and the same witnesses persist. Every closed subset failing to contain a curve omits all but finitely many of its points. This proves minimality and the closure assertion.
\end{proof}

For $D=\varnothing$, the same locus is the union of positive-dimensional images of abelian varieties by morphisms over $\bar K$. Each exceptional curve is dominated by an elliptic curve. Conversely, let an abelian variety dominate an image of dimension $j>0$ and lift rationally to a smooth projective resolution of that image. If the latter were of general type, it would have two independent pluricanonical forms of the same order $m$. Pullback gives sections of $(\Omega^j)^{\otimes m}$ on the abelian variety, first in codimension one by properness, then everywhere. They are constant vectors in a trivial bundle and lie generically in a common line. They are thus proportional over the constants, contradicting injectivity of pullback in characteristic zero.

\begin{corollary}\label{cor:binary}
One can decide whether a squarefree binary form $F$ of degree $n\ge5$ over $K$ induces an injection $K^2\to K$, producing a collision if one exists.
\end{corollary}
\begin{proof}
Use Poonen's reduction \cite[Remarks 1.2--1.4]{PP}. The surface $F(x,y)=F(z,w)$ in $\PP^3$ is smooth since the two partial derivatives vanish simultaneously only at the affine origin by Euler's identity and squarefreeness. It is geometrically integral since positive-degree surface components must intersect. Its canonical bundle is $\OO(n-4)$ by adjunction. By \Cref{thm:surface} we can test whether the closure of its rational points is contained in the line $x=z$, $y=w$. If it is not, enumeration finds a point off that line, and any coordinate representative gives the desired collision.
\end{proof}

\section{Deciding two notions of specialness}\label{sec:special}

For the next reduction we must find a curve on which to bound heights, without being given a pencil. We work geometrically in characteristic zero. The decision algorithm in this section uses classical surface theory, independently of \VV, \GG\ and \SSha.

\subsection{Definitions and statement}

Let $Y$ be a smooth geometrically integral quasi-projective surface. Following \cite[Definitions 1.1--1.4]{BJ}, work over the algebraic closure. A rational map is \emph{strictly rational} if it becomes a morphism to the given target after a proper birational modification of the source. A smooth $Y$ is \emph{weakly special} if no connected finite \'etale cover admits a dominant strictly rational map to a positive-dimensional variety of log general type. One may resolve the target, taking the graph and resolving the source further. These operations preserve properness over the original source when the target resolution is proper.

For a dominant morphism $f:Y'\to B$ of smooth varieties and a prime divisor $Q$ of $B$, consider the components of $f^*Q$ dominating $Q$. If their multiplicities are $a_i$, write $m_Q=\min_i a_i$, $n_Q=\gcd_i a_i$. Both are $\infty$ for the empty list. Put
\[
 \Delta_w(f)=\sum_Q (1-1/w_Q) Q,\qquad w=m,n,\qquad 1/\infty=0.
\]
Only finitely many terms are nonzero by generic smoothness and constructibility. A dominant rational map from $Y$ to a smooth target is \emph{of general type} if for every smooth proper birational model $B$ of the target and every proper birational modification $Y'\to Y$ with smooth source resolving the map to $f:Y'\to B$, the divisor $K_B+\Delta_m(f)$ is big. Thus $B$ must be proper over the ground field and birational to the original target. On the source side $Y'\to Y$ must be proper, while $Y'$ itself can be nonproper. We say $Y$ is \emph{special} if no such map to a positive-dimensional target exists.

For a smooth projective base curve $C$ define
\begin{equation}\label{eq:delta}
 \delta_f(w)=2g(C)-2+\sum_{b\in C}(1-1/w_b).
\end{equation}
The empty fibres and the multiplicities in this expression are computed on the open source. In particular a fibre of a compactification supported in the boundary contributes one.

\begin{theorem}[Geometric decision]\label{thm:special}
Over any explicitly presented finitely generated field of characteristic zero one can decide both geometric Campana specialness and geometric weak specialness of $Y$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\bk(Y)=2$, both fail. If $\bk(Y)=0$, both hold.
\item For $\bk(Y)=1$ or $-\infty$ one computes, over a finite extension, a proper birational modification $Y'\to Y$ with smooth source and a dominant morphism $f:Y'\to C$ to a smooth projective curve with geometrically integral generic fibre, such that
\[
 Y\text{ is special}\ \Longleftrightarrow\ \delta_f(m)\le0,\qquad
 Y\text{ is weakly special}\ \Longleftrightarrow\ \delta_f(n)\le0,
\]
except for a recognizable case of $\bk(Y)=-\infty$ in which both hold without constructing $C$.
\end{enumerate}
\end{theorem}

We first remove targets of dimension two and settle log Kodaira dimension zero. We then find $C$ from a semiample model or a covering family of affine lines. Factorization deals with all possible maps to curves, including maps from covers for the second test.

\subsection{Surface models and the dimension test}\label{subsec:surfmmp}

Take a smooth projective compactification $X_1$ with reduced simple normal crossings boundary $D_1$ and let $J=K_{X_1}+D_1$. By Fujino \cite[Theorem 1.1]{Fuj}, if $J$ is pseudoeffective there is a birational contraction $\phi:X_1\to T$ onto a normal projective $\Q$-factorial surface with $B=\phi_*D_1$ and $K_T+B$ semiample. There is a comparison
\begin{equation}\label{eq:mmp}
 mJ\sim\phi^*N+R,\qquad
 N\text{ base point free},\qquad R\ge0\text{ exceptional},
\end{equation}
where $N$ is a Cartier multiple of $K_T+B$ and $m>0$. Indeed each negative extremal contraction contributes an effective exceptional difference, by intersection with the contracted curve of negative square. Pulling back and clearing denominators gives \eqref{eq:mmp}. Sections of multiples of $N$ and $mJ$ agree by normality and pushforward across codimension two.

Search for \eqref{eq:mmp} and, independently, for a very ample divisor $A$ with $J\cdot A<0$. On a smooth surface a functional separating $J$ from the closed effective cone is a nef class by the nondegenerate intersection pairing and the identification of curves with divisors. Perturb it to an ample rational class and take a very ample multiple. Thus this second search succeeds exactly in the nonpseudoeffective case, yielding $\bk=-\infty$. For the first search any normal projective target, verified birational contraction, generated bundle and exceptional comparison \eqref{eq:mmp} suffice. Normality can be checked by normalization. The dimension of the image of a generating system is $\bk$, since the associated bundle is pulled back from a hyperplane bundle and the Stein factor is finite over that image. This two-sided search is akin to the certificate method of \cite[Lemma 8.20]{PTV} for numerical equivalence.

Here and later the complex surface results apply by embedding the field of definition in $\C$. To descend a witness for \eqref{eq:mmp}, spread the projective target, shrink for geometrically normal integral fibres, and spread the birational open, line bundles, generating sections, isomorphism and finite images of exceptional components. Geometric normality is open in a flat projective family with geometrically normal generic fibre. These data specialize at an algebraic point. Thus enumeration over finite extensions suffices. The two certificates persist under further algebraically closed extension.

\subsection{Eliminating surface targets}

\begin{lemma}\label{lem:surftarget}
There is a general type map from $Y$ to a surface exactly when $\bk(Y)=2$. Finite \'etale covers preserve log Kodaira dimension. A dominant strictly rational map to a surface of log general type forces the source surface to be of log general type.
\end{lemma}
\begin{proof}
Suppose first that a general type map to a surface exists. A smooth projective target model $B$ gives a generically finite rational map $X_1\dashrightarrow B$. There are only finitely many curves on $X_1$ contracted to points since the map is quasi-finite on a dense open. We change the target to keep track of these divisors. In higher-dimensional bases a map to its orbifold base need not automatically respect the orbifold multiplicities at exceptional divisors, as illustrated by \cite[Theorem A]{Bar}.

For each contracted curve the restriction of its divisorial valuation to the target field is nontrivial and has residue field of transcendence degree one, since the field extension is finite. Choose a function of value zero with transcendental residue for each such restriction. Resolve the associated maps from $B$ to $\PP^1$ simultaneously to obtain $B'$. The centres on $B'$ cannot be closed points, since evaluation there would give constant residues. Centres already divisorial remain divisorial. Thus every prime of $X_1$ has a divisorial centre on $B'$.

Resolve the map over $Y$ to $g:Y'\to B'$. At a prime $A$ of $X_1$ over a prime $Q$ on $B'$, let the order of the local parameter of $Q$ be $e$. The Jacobian vanishes to order at least $e-1$. For $A$ in the interior, its strict transform contributes to the minimum, giving $m_Q\le e$. Hence $e(1-1/m_Q)\le e-1$. At a boundary prime there is one more allowed pole, which covers even $m_Q=\infty$. After clearing denominators the pullback of forms therefore gives injections
\[
 H^0(B',l(K_{B'}+\Delta_m(g)))\hookrightarrow H^0(X_1,lJ)
\]
for sufficiently divisible $l$. Regularity is checked in codimension one and injectivity holds by generic separability. The left side has quadratic growth.

Conversely, when $J$ is big take the identity on function fields. For any smooth proper target model and resolving source modification use a common smooth projective model dominating $X_1$ and the target. It may be obtained by compactifying the graph and resolving, using Chow's lemma if needed. Over $Y$ arrange that it maps properly and surjectively onto the given source modification, by taking the graph over $X_1$ and using properness over $Y$. Its boundary is the reduced inverse image of $D_1$. Over the generic point of a target divisor the birational morphism has a unique divisor of index one. That generic point is hit by the open modification exactly when the divisor meets the common open. Consequently the pushforward of the big log canonical divisor is the target canonical divisor plus the empty-fibre divisors, namely its orbifold adjoint. Pushforward of sections shows bigness. This proves the assertion about the identity.

For a connected finite \'etale cover normalize $X_1$ in its field, writing $\pi:Z\to X_1$ and $D_Z$ for the reduced inverse boundary. In codimension one the ramification formula gives
$K_Z+D_Z=\pi^*J$. On resolving $Z$ with this boundary, log pluricanonical sections push to sections of multiples of $\pi^*J$. Conversely one can pull sections from $X_1$ to the resolution by the logarithmic calculation of \Cref{sec:models}. Finite pullback does not raise the Iitaka dimension. For two sections $s,t$ of the same multiple upstairs with $t\ne0$, the coefficients of $\Nm(s-\lambda t)$ are sections of a common multiple downstairs by normality. Dividing by the nonzero leading coefficient yields a polynomial for $s/t$ over the field of section ratios downstairs. The norm of a nonzero section separately handles dimension $-\infty$. This proves invariance. Finally, for a strictly rational dominant map to a log general type surface, lift to a smooth target resolution and resolve the map on compactifications. Pulling back the target log forms gives bigness on the source by the same codimension-one argument.
\end{proof}

\subsection{Log Kodaira dimension zero}

Suppose $\bk(Y)=0$. In \eqref{eq:mmp} the generated divisor has zero-dimensional image. Thus the pullback $\alpha$ of a very ample divisor from $T$ is a movable curve class with $J\cdot\alpha=0$. On resolving a rational map to a projective curve $C$ by further blowups with the reduced inverse boundary, $J$ changes by pullback and an effective exceptional divisor. This follows from the point blowup formula, with coefficient one for an interior centre and $2-r$ at a point on $r=1,2$ boundary branches. Thus pseudoeffectivity and zero intersection with the pulled-back class persist.

Write $f$ for the resulting map on the open and $\bar f$ for its extension. Use the same letters $X_1,D_1,J,\alpha$ on the modified surface. Saturate the image of the base differentials in $\Omega^1_{X_1}(\log D_1)$ to obtain a rank-one subsheaf $\mathcal L$. At a multiplicity-$e$ component, a pulled-back base differential vanishes to order at least $e-1$ and to order at least $e$ in the logarithmic bundle at a boundary component. Hence
\[
 c_1(\mathcal L)\ \ge\ \bar f^*(K_C+\Delta_m(f))
\]
up to an effective rational divisor. Positive orbifold degree would make the right side intersect $\alpha$ positively, since a general fibre moves and is not contracted by the birational map to $T$. But Campana--P\u{a}un \cite[Theorem 1.3]{CP}, applied to this reduced simple normal crossings pair, gives nonnegative intersection with $\alpha$ for the determinant of the torsion-free quotient by $\mathcal L$. The sum is $J\cdot\alpha=0$, a contradiction.

Thus no general type curve map exists. The same applies on each connected finite \'etale cover by \Cref{lem:surftarget}. A strictly rational map to an open curve of log general type would have empty fibres over all its punctures and hence positive orbifold degree. Together with \Cref{lem:surftarget} this proves both assertions for dimension zero of the log canonical series. For dimension two take the identity for both tests.

\subsection{Finding the base that controls all curve maps}

In log Kodaira dimension one apply Stein factorization to the map from $X_1$ in \eqref{eq:mmp}. The base $C$ is a smooth projective curve, and the geometric generic fibre is integral in characteristic zero. A general fibre $F$ avoids the exceptional divisor and meets horizontal boundary components transversely. Adjunction gives
\[
 0=J\cdot F=2g(F)-2+\#(F\cap D_1).
\]
We use the restriction $f:Y\to C$, whether the general open fibre is a complete genus-one curve or a twice-punctured rational curve.

For $\bk=-\infty$ write $k$ for the algebraically closed field. Keel--McKernan \cite[Theorem 1.1]{KM} gives a dense open covered by images of nonconstant maps from $\A^1$ over $\C$. We can compute a dominant generically finite morphism
\begin{equation}\label{eq:family}
 \Phi:T_0\times\A^1\longrightarrow Y
\end{equation}
with $T_0$ a smooth integral curve. Indeed each map extends to $\PP^1$ in a projective compactification. For each degree, tuples of binary forms with no common zero, landing in the compactification and avoiding its boundary at all finite arguments, are given by constructible conditions. Over the uncountable field $\C$ the countably many families cannot all have nondense images, since an open in an integral variety is not a countable union of proper closed subsets (reduce by Noether normalization to affine space and induct on dimension). Dominance of evaluation on a stratum is tested by elimination. At a general smooth parameter and argument the evaluation has rank two with nonzero derivative in the affine line direction. Take a smooth locally closed parameter curve with a complementary tangent, by cutting with local coordinates, and shrink. This proves existence over $k$ by finite data and gives a terminating search. The same construction works with $\Gm$ when maps from that curve cover an open.

For this one family form the intersection
\begin{equation}\label{eq:intersect}
 F=k(Y)\subset k(T_0)(z),\qquad L=F\cap k(T_0),
\end{equation}
where $z$ is the affine parameter. The extension of $F$ in the display is finite. We now describe an effective test for $L=k$.

\begin{lemma}\label{lem:field}
Take any nonconstant $a\in k(T_0)$ and let $L_0\subset F$ be generated over $k$ by the coefficients of its monic minimal polynomial over $F$. Then $\trdeg_k L_0=2$ exactly when $L=k$. Otherwise $L$ is the relative algebraic closure of $L_0$ in $F$ and gives a computable curve map $f:Y'\to C$ with geometrically integral generic fibre of nonpositive log canonical degree.
\end{lemma}
\begin{proof}
Since $a$ is algebraic over $L_0$, the transcendence degree is positive. If $L\ne k$, then $k(T_0)/L$ is algebraic. All $F$-conjugates of $a$ are algebraic over $L$, so $\trdeg_k L_0=1$. Conversely, in transcendence degree one, $L_0(a)$ is algebraic over $k(a)$. Thus $L_0$ lies in $k(T_0)$, which is relatively algebraically closed in $k(T_0)(z)$. The same reasoning applies to every element of $F$ algebraic over $L_0$. This proves the assertion about the intersection.

Compute the polynomial by elimination and the transcendence degree by algebraic independence tests. Resolve the map to $\PP^1$ given by a nonconstant element of $L_0$ on the projective compactification, and take its Stein factorization. The curve of the finite factor has function field $L$, since $L_0$ is finite over the rational field just chosen. In both cases of Stein factorization one can search for a compatible factorization through a smooth projective curve with finite second arrow and geometrically integral generic fibre for the first. These are finite checks using field operations and geometric decomposition. Restrict the first arrow to the inverse image $Y'$ of $Y$. Use additional blowups to ensure simple normal crossings at infinity.

The rational lift of \eqref{eq:family} to $Y'$ over $Y$ exists on a dense open and extends in codimension one by properness over $Y$. Indeterminacy on this smooth surface is therefore at most finite. After shrinking $T_0$ the whole family lifts. Its composition with $f$ is constant in $z$ by \eqref{eq:intersect}. On the geometric generic fibre we obtain a nonconstant map from $\A^1$, after the finite base extension to $k(T_0)$. The completed fibre thus has genus zero and at most one puncture by Riemann--Hurwitz and surjectivity on completions.
\end{proof}

\subsection{Minimum multiplicity and specialness}\label{subsec:minimum}

For a curve target both $m_b$ and $n_b$ are unchanged by further proper birational modification of the smooth open source. The original divisors persist at their generic points. At any new divisor the order of a local base parameter is a nonnegative integer combination of the old orders by local factorization on the smooth source, with at least one positive term if the image is $b$. Empty fibres stay empty. A common resolution therefore compares any two modifications. The smooth projective model of the base is unique. Thus positive $\delta_f(m)$ is precisely the general type condition for this curve map.

If $h:C\to B_0$ is finite between smooth projective curves and $g=hf$, then
\[
 m_y(g)=\min_{b\mapsto y}e_b(h)m_b(f),\qquad
 K_C+\Delta_m(f)\ \ge\ h^*(K_{B_0}+\Delta_m(g)).
\]
The difference at $b$ using the ramification formula is $e_b(h)/m_y(g)-1/m_b(f)\ge0$, including at missing fibres.

Now suppose a general type map to a curve $B_0$ is resolved on a modification of $Y$. A map from a smooth open curve $\bar F\setminus P$ into that modification with nonconstant projection $h:\bar F\to B_0$ satisfies
\begin{equation}\label{eq:orbcurve}
 K_{\bar F}+P\ \ge\ h^*(K_{B_0}+\Delta_m).
\end{equation}
At an interior point the order of a base parameter is at least the minimum multiplicity, by factoring the fibre equation at the image point. At a puncture the extra unit of degree absorbs the possible deficit. This proves \eqref{eq:orbcurve} by Riemann--Hurwitz. The projection must consequently be constant for every such curve of nonpositive log degree.

In log Kodaira dimension one use the general fibres above, which avoid the finitely many centres of a source modification. Constancy implies factorization through $C$ by relative algebraic closedness of its field. In negative log Kodaira dimension lift \eqref{eq:family} to the modification as in \Cref{lem:field}. Constancy forces the pullback of the field of $B_0$ into $L$. For $L=k$ this is impossible. Otherwise we again have a factorization by a finite morphism from $C$. The preceding inequality for finite maps proves the minimum test in \Cref{thm:special}.

\subsection{Divisible fibres and weak specialness}

Let $P$ denote the empty fibres on $C$. Suppose first that $\delta_f(n)>0$. By \Cref{lem:covers} choose a connected finite cover $h:C'\to C$ with all indices over $b\notin P$ equal to $n_b$. Write $P'=h^{-1}(P)$ with reduced structure. Then
\[
 2g(C')-2+\#P'=\deg(h)\delta_f(n)>0.
\]
Normalize $Y'\times_C C'$. This product is integral since it is finite flat over $Y'$ and its generic algebra is a field by geometric integrality of the generic fibre of $f$. Its normalization is finite \'etale over $Y'$. Indeed at the generic point of a fibre component of multiplicity $a$, after strict henselization the local equation is $v^{n_b}=u^a$ up to a unit which has an $n_b$-th root. Since $n_b\mid a$, the normalized branches are unramified. Horizontal divisors lie over the \'etale locus of the base cover. Purity of the branch locus \cite[Tag 0BMB]{Stacks} applies to the normal source and regular target.

The normalization of $Y$ in this same finite field extension is also \'etale by purity since the modification is an isomorphism at codimension-one points of $Y$. Its pullback to $Y'$ is the preceding cover by normality and equality of function fields. We have obtained a connected finite \'etale cover of $Y$ admitting a dominant strictly rational map to $C'\setminus P'$ of log general type.

Conversely suppose a connected finite \'etale $V\to Y$ admits a dominant strictly rational map to a variety of log general type. By \Cref{lem:surftarget} in the cases under consideration this gives a map $g:V\dashrightarrow B^\circ$ to a smooth open curve of positive log degree. Write $\bar B$ for its completion. Two cases must be distinguished.

\paragraph{No base in \eqref{eq:intersect}.}
If $L=k$, record the unordered list of all $g$-values above a general point of $Y$ in $\Sym^{[V:Y]}\bar B$. This gives a rational map by taking conjugates. Pull back the cover to a general affine line of \eqref{eq:family}. Each connected geometric component of the pullback is an affine line by Riemann--Hurwitz. It maps nonconstantly to $V$, so lifts through a proper resolving modification by the valuative criterion, since it meets the isomorphism open at its generic point. The composition into $B^\circ$ is constant on each component. Thus the unordered list is constant along the general line, and the function field of its image pulls back into $L=k$. A fixed finite list contradicts dominance of $g$.

\paragraph{A base curve exists.}
Write $V'=V\times_Y Y'$ and let $C'$ be the normalization of $C$ in the relative algebraic closure of $k(C)$ in $k(V)$. We have a finite map $h:C'\to C$ and a morphism $V'\to C'$ by normality. The geometric components above a general open fibre of $f$ are finite \'etale covers of it. Their log canonical degrees are nonpositive by Riemann--Hurwitz including the punctures. The map $g$ is constant on each, using its resolution and the same curve argument as before. Thus $g^*k(\bar B)$ is algebraic over $k(C)$ inside $k(V)$, giving a nonconstant $u:C'\to\bar B$.

Fix $b\notin P$, any $b'$ above it and any component $A$ of multiplicity $a$ above $b$ in $Y'$. There is a component of $V'$ above $A$ mapping to $b'$. Indeed $V'\to Y'\times_C C'$ is finite and dominant, hence surjective, since the target is integral by the finite flat argument above. Take a point over $(\eta_A,b')$. Comparing orders there gives $e_{b'}(h)\mid a$ by \'etaleness over $Y'$. Thus $e_{b'}(h)\mid n_b$ and Riemann--Hurwitz gives
\[
 2g(C')-2+\# h^{-1}(P)\le\deg(h)\delta_f(n).
\]
Every $b'\notin h^{-1}(P)$ has a nonempty fibre. On a common proper modification resolving $g$ the maps to $\bar B$ agree everywhere by separatedness, so $u(b')\in B^\circ$. Hence the left side must be positive. This proves the gcd test.

\paragraph{Computability of the weights.}
On the smooth projective model carrying the morphism to $C$, mark the critical values, the images of vertical boundary components and the branch values of horizontal ones, including images of crossings. Outside these finite sets the open fibres are nonempty and reduced. At the marked points decompose the fibre divisor geometrically, compute the orders of the local base parameter and discard precisely the components contained in the boundary. These are finite polynomial and local length computations. All numerical comparisons are rational. This completes the proof of \Cref{thm:special}.

\section{Effective reduction to finitely many fibres}\label{sec:orb}

The geometric tests have produced a base of positive orbifold degree whenever the smooth surface is nonspecial and $\bk<2$. In this section the minimum multiplicity supplies an explicit saving in the truncated count. We use this saving over a single auxiliary number field and descend a finite collection of curves to the field of the requested solutions.

\begin{proposition}\label{prop:orb}
Let $Y$ be a smooth quasi-projective surface over a number field $K$ and suppose a dominant map $f:Y'\to C$ as in \Cref{thm:special} with $\delta_f(m)>0$ is given over a finite extension. For an integral input, or for rational points when $Y$ is projective, one can compute a closed subset of dimension at most one in the projective closure containing all solutions. No hypothesis on Tate--Shafarevich groups is needed for this step.
\end{proposition}

\begin{proof}
If the given modification is only proper, resolve the induced rational map to $C$ on a smooth projective compactification of $Y$ and restrict over $Y$. By the common resolution argument in \Cref{subsec:minimum}, the resulting projective modification has the same minimum multiplicities and empty fibres. Fix this projective modification first. Then choose a finite extension $L/K$ defining the data, all marked points and every geometric component of the finitely many marked fibres of this final map. The marked points are those with $m_b>1$, including $m_b=\infty$. Set
\[
 D_C=\sum_{m_b>1}[b],\qquad
 \Delta=\Delta_m(f)=D_C-\sum_{1<m_b<\infty}m_b^{-1}[b].
\]
Include in the answer the complement of a dense isomorphism open for $Y'\to Y$, taking closure. Its dimension is at most one. At the remaining points the generic lift is unique. We first show that, apart from the marked values themselves, every projection $y$ of such a lift has computably bounded height over $L$.

\paragraph{Contact multiplicities.}
Take a finite set $S$ of places of $L$ containing the archimedean places, all denominator primes of $R$, and enough primes to spread the input isomorphism, the projective modification, the map to the curve and the fibre identities. For the unrestricted projective problem start with a proper model. Ensure that the base curve is smooth proper over the resulting ring and that the marked sections are disjoint. For each marked $b$ with $1<m_b<\infty$ spread the Cartier factorizations of the fibre on the open modification and for infinite weights spread the empty preimage. A finite affine cover, equations of local units and their inverses suffice. All these choices precede the choice of a solution.

Outside $S$ the lifted point is integral by properness of the modification over the model, including when its reduction is outside the isomorphism open. If $y\notin D_C$ reduces to $b$ at such a place $v$, a local parameter for the section $b$ pulls back near the reduction to
\[
 f^*t_b=u\prod_i g_i^{a_{b,i}},
\]
where $u$ is a unit and the $g_i$ cut out the components through the reduction. Since the valuation is positive, it is at least $m_b$. Reduction to an empty fibre value is impossible. This argument includes crossings and nonreduced fibres.

\paragraph{Compatible heights.}
For each finite marked weight choose generated bundles $M_b$ and $N_b=M_b+[b]$ on $C$ by taking a sufficiently positive $M_b$. Include among the generators of $N_b$ the products of the generators of $M_b$ with the defining section of $[b]$. Define $h_{[b]}=h_{N_b}-h_{M_b}$. Enlarge $S$ to ensure generation and the indicated section identities on the model. For $y\ne b$ the height difference is the sum of logarithms of ratios of the local maximum of all coordinates to the maximum of the included products, divided by $[L:\Q]$. This follows by the product formula applied to the common nonzero scalar. All summands are nonnegative, and outside $S$ their numerators before division are the intersection orders times $\log\#\kappa(v)$. We have therefore arranged
\begin{equation}\label{eq:cost}
 N^{(1)}_S(D_C,y)\le \sum_{1<m_b<\infty}m_b^{-1}h_{[b]}(y)
\end{equation}
with zero additional error for these presentations.

Choose a very ample $H$ and rational $\eta>0$ with $2\eta\deg H<\delta_f(m)$. Write $K_C+D_C=G-T$ with very ample bundles and choose embedding tuples. Put
\[
 h_{K_C+\Delta}=h_G-h_T-\sum_{1<m_b<\infty}m_b^{-1}h_{[b]}.
\]
To compute its comparison constant, for sufficiently divisible $q$ use
\[
 P=qG+\sum_b(q/m_b)M_b,\qquad
 Q=qT+\sum_b(q/m_b)N_b+2q\eta H,
\]
where both sums are over finite marked weights. The difference has positive degree, so a search through multiples finds a nonzero section. With product tuples \Cref{lem:compare} yields
\[
 h_{K_C+\Delta}(y)\ge 2\eta h_H(y)-B
\]
off the finite zero set, with computable $B$.

\paragraph{The list of fibres.}
Apply \eqref{eq:V} on $(C,D_C)$ over $L$ with the height $h_G-h_T$, error bundle $H$, tolerance $\eta$ and degree bound one. The field in the discriminant term is exactly $L$. Subtracting the sum in \eqref{eq:cost} and using the lower comparison gives
\[
 \eta h_H(y)\le d(L)+C_V+B
\]
outside the computable finite exceptions. Enumerate the bounded candidates as in \Cref{prop:nflist}, and add all $L$-rational exceptions, zeros and marked points. We do not need to decide which values can actually be lifted at this stage.

For every listed value take the closure of the image of its full open fibre in the original projective closure. Include the previously reserved subset and take the union with all conjugates over $K$. It descends, has dimension at most one and contains every required solution. This proves the proposition.
\end{proof}

Applying \Cref{prop:curves} now uses the original field and original ring. In particular neither the degree of $L$ nor the enlarged place set in \eqref{eq:cost} enters \Cref{tab:types}. The containment of \Cref{prop:orb} already rules out potential density, as does \Cref{prop:residual} in log general type. This implication uses only \VV. Allowing a finite type model without separatedness in the definition of potential density has the same effect, since after inverting finitely many primes it is isomorphic to a separated spread of the generic fibre.

\begin{example}[The two weights give different answers]\label{ex:bj}
Consider $Y=\A^2\setminus\{x^2y^3=1\}$ and $t=x^2y^3$ as in \cite[Theorem A]{BJ}. The general fibre is $\Gm$, the values $1,\infty$ are missing and the multiplicities over zero are $2,3$. Thus
\[
 \delta_t(m)=-2+1+1+\tfrac12=\tfrac12,\qquad
 \delta_t(n)=-2+1+1=0.
\]
The map gives the minimum obstruction and the gcd permits weak specialness, as proved in the cited work. For the standard integral model $t-1$ is a unit. When $t\ne0$ any positive valuation of $t$ away from the allowed places is at least two. Formula \eqref{eq:cost} uses precisely this saving. The zero fibre contributes the two axes, which must be processed even though the height argument omitted zero.

To see the local computation explicitly, take the model over $\OO_{K,S}$ given by adjoining the inverse of $x^2y^3-1$. For a candidate $t\ne0,1$ in $K$, check that $t$ is integral and $t-1$ is a unit. Set $z=xy$. The equations become
\[
 x=z^3/t,\qquad y=t/z^2,\qquad
 \left\lceil v(t)/3\right\rceil\le v(z)\le
 \left\lfloor v(t)/2\right\rfloor\quad(v\notin S).
\]
All but finitely many intervals force valuation zero. Each admissible valuation vector gives either no parameter or a coset of $\OO_{K,S}^{\times}$, by the calculation in \Cref{sec:curves}. By \VV\ there are only finitely many fibres to test. In the plane embedding the two axes already contribute order $T^{[K:\Q]}(\log T)^{\#S-1}$ by \Cref{lem:lattice}, and all other fibres together contribute at most order $(\log T)^{\#S-1}$.
\end{example}

\section{A uniform exceptional set on an affine surface}\label{sec:affine}

We now vary the field and the allowed primes. Let $Y\subset\A^N_K$ be a geometrically integral affine surface over a number field, possibly singular. Use the projective closure $X$ and the boundary at infinity $D$. Define $\bk(Y)$ using a marked resolution as in \Cref{sec:intro}. Thus the smooth open used to define $\bk$ maps properly and birationally to $Y$. Fix a separated finite type model $\U$ over $\OO_{K,S_0}$ with a specified generic identification. For finite $L/K$ in a fixed algebraic closure and finite $S\supseteq S_0$ including infinity write
\[
 \Sigma(L,S)=\U(\OO_{L,S_L})\subset Y(L).
\]
Throughout this section the model is held fixed under base change.

\begin{theorem}[Affine criterion]\label{thm:affine}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\bk(Y)=2$.
\item A proper closed subset of $Y_{\bar K}$ contains the images of all nonconstant morphisms $\Gm\to Y_{\bar K}$.
\item The closures of those images comprise only finitely many distinct curves.
\item There exists a proper closed $Z\subset Y_{\bar K}$ such that $\Sigma(L,S)\setminus Z$ is finite for every $L,S$.
\item For every integer $d\ge1$ and finite $S\supseteq S_0$ there is a proper closed $Z_{d,S}\subset Y_{\bar K}$ such that $\Sigma(L,S)\setminus Z_{d,S}$ is finite for each $[L:K]\le d$.
\end{enumerate}
In the affirmative case the least sets in \textup{(ii)} and \textup{(iv)} coincide and are computable. For each individual input \VV\ suffices for the full description of \Cref{thm:surface}.

One can decide, without using \VV\ or \GG, whether \textup{(i)} holds. If it fails one can compute $K_0/K$, $S\supseteq S_0$, $d$ and $b$ such that for every proper closed $Z\subset Y_{\bar K}$ there are $L\supseteq K_0$ with $[L:K]\le d$ and a Laurent parametrization over $L$ with exponents in $[-b,b]$ giving infinitely many distinct points of $\Sigma(L,S)\setminus Z$. Given equations of $Z$, the field and the parametrization can be found.
\end{theorem}

The finiteness in (v) is separate for each $L$. In particular it allows the number and heights of isolated points outside $Z_{d,S}$ to vary with $L$. The reverse direction has to put an infinite set in \emph{one} of these fields for each proposed $Z$.

\subsection{The positive case and the moving curves}

A nonconstant map from $\Gm$ to $Y_{\bar K}$ induces a nonconstant map from $\PP^1$ to the smooth completion of the normalization of its image closure. The inverse image of all punctures lies in $\{0,\infty\}$. Hence the completion is rational with at most two punctures, and at least one by affineness. Conversely the open normalization of every such curve is covered by $\Gm$, using $z\mapsto z+z^{-1}$ for $\A^1$. Thus in log general type \GG\ identifies their union with the proper closed $E^0$. By \Cref{prop:minimum} the same set is least in (iv), since any enlarged set of places in a finite extension is contained in the places above some enlarged set downstairs. This proves all positive assertions. Conditions (ii) and (iii) are equivalent on a surface by dimension, and (iv) implies (v).

For the reverse implication we prove a geometric statement using only classical results.
\begin{lemma}\label{lem:sweep}
If $\bk(Y)<2$, an open subset of $Y_\C$ is covered by nonconstant images of $\Gm$. In log Kodaira dimension zero there is in addition a dominant generically finite morphism
\begin{equation}\label{eq:minimal}
 W_0\setminus A_0\longrightarrow Y_{\bar K},
\end{equation}
where $W_0$ is $\PP^2$ or a Hirzebruch surface and $A_0$ is a nonempty reduced anticanonical divisor.
\end{lemma}
\begin{proof}
Resolve to $(X_1,D_1)$ as in \Cref{subsec:surfmmp}. The pullback $P_1$ of the hyperplane at infinity is effective, big and nef with support $D_1$. Its support is connected. Otherwise write it as two nonzero disjoint parts. Each has nonnegative square by nefness, and at least one has positive square, violating the Hodge index theorem since the other is effective and numerically nonzero.

For $\bk=-\infty$ apply \cite[Theorem 1.1]{KM} to $X_1\setminus D_1$ and precompose the affine lines with the surjection from $\Gm$. Curves through the birational isomorphism open remain nonconstant on $Y$. In the other cases use the actual semiample model $\phi:X_1\to T$ from Fujino's theorem. The pushforward $P_T=\phi_*P_1$ is big and nef. Intersect with pullbacks of effective $\Q$-Cartier curves to check nefness, and use negative definiteness of the exceptional intersection form to get $P_T^2\ge P_1^2$. Since some boundary component survives, connectedness implies
\begin{equation}\label{eq:boundary}
 \phi(D_1)=\Supp P_T=\Supp B,\qquad B=\phi_*D_1 .
\end{equation}
Indeed a contracted connected boundary chain meets a surviving component and maps to a point of it. The affine coordinates of $Y$ on $\phi^{-1}(T\setminus B)$ descend by $\phi_*\OO_{X_1}=\OO_T$. All defining equations hold on a dense open and hence everywhere, giving a birational morphism $T\setminus B\to Y$ even for singular $Y$.

For $\bk=1$ a general fibre $F$ of the semiample fibration misses the singularities of $T$ and meets the horizontal boundary transversely. We have
\[
 0=(K_T+B)\cdot F=2g(F)-2+\#(F\cap B).
\]
The intersection with $B$ is nonempty since otherwise $P_T\cdot F=0$, contrary to the Hodge index theorem and $F^2=0$. Thus the general open fibres are copies of $\Gm$.

For $\bk=0$ the reduction to \eqref{eq:minimal} is proved in \Cref{app:zero}. On a Hirzebruch surface the ruling meets the boundary in degree two. On the plane the boundary is a cubic. Use the pencil through a singular point if one exists, and the tangent lines if the cubic is smooth. In the latter case there are infinitely many distinct tangents, so their constructible union is dense. In all cases general members are rational with at most two punctures. On a dense open where \eqref{eq:minimal} is quasi-finite, a curve through a point cannot be contracted. Constructibility and dominance now give the asserted open on $Y$.
\end{proof}

\subsection{A bounded Laurent family with uniform denominators}

\begin{proof}[Completion of the proof of \Cref{thm:affine}]
The test of \Cref{subsec:surfmmp} on the resolution decides (i). When it fails, form the parameter scheme for
\begin{equation}\label{eq:laurent}
 z\longmapsto\left(\sum_{\ell=-b}^{b}a_{j\ell}z^\ell\right)_{j=1}^N
\end{equation}
by substitution in the equations of $Y$, requiring at least one coefficient with $\ell\ne0$ to be nonzero. Every map from $\Gm$ to the affine target occurs for some $b$. By \Cref{lem:sweep} and uncountability, for some $b$ a geometric component has dominant evaluation. Search by increasing $b$ using elimination. Choose a finite extension $K_0$ defining the component and replace it by a nonempty reduced affine open $T_0$. All its parameters still give nonconstant maps.

Take a finite surjective Noether normalization $T_0\to\A^r_{K_0}$ and compute a set of $M$ module generators of the coordinate ring over the polynomial ring. Monic equations for the algebra generators give such a set by bounded monomials. Compute also monic equations for every $a_{j\ell}$. Enlarge $S_0$ to $S$ once so that $2$ is a unit, the model is identified with the spread of the given affine equations, and the coefficients of all these monic equations are integral away from $S_{K_0}$. Use the primes below the denominators occurring over $K_0$.

For each vector in $\Z^r$ every geometric point $u$ above it has
\[
 [K_0(u):K]\le M[K_0:K]=d
\]
by the dimension of the fibre algebra. All $a_{j\ell}(u)$ are integral outside $S_{K_0(u)}$ by the monic equations. The values at $z=2^j$, $j\ge1$, are therefore integral there, including all negative powers.

Fix a proposed $Z$. The parameters sending the entire curve into $Z$ form a proper geometric closed subset of $T_0$, by coefficient comparison and dominance. Its image in $\A^r$ is proper closed by finiteness. Choose an integer vector outside it by Zariski density and select $u$ above that vector. Then in the one field $L=K_0(u)$ the curve gives infinitely many distinct values, only finitely many of which can belong to $Z$. This violates (v) and rules out (ii) and (iii). The coefficients of $Z$ enter the choice of vector but need not lie in $L$. If desired one may pad the witnessing fields to the common degree $\operatorname{lcm}(1,\ldots,d)$ by Eisenstein extensions. This last degree concerns the fields, not the minimal fields of their points.
\end{proof}

\subsection{The witnessing degree can be arbitrarily large}

Let $q\ge3$, take distinct $K$-rational points $p_1,\ldots,p_q$ of $\PP^1$ and set
\[
 Y=(\PP^1\setminus\{p_1,\ldots,p_q\})\times\Gm.
\]
The log canonical bundle on the product compactification comes from the first factor of degree $q-2$, so $\bk(Y)=1$. The least $d$ for which some fixed $S$ defeats every $Z_{d,S}$ in (v) is $\lceil q/2\rceil$. If $q>2d$, Levin \cite[Theorem 1.3 and the discussion following it]{Lev} gives finiteness of the union of degree-at-most-$d$ integral points of the first factor. Indeed no map of degree at most $d$ can send all punctures into two values. After enlarging $S$ to spread the projection this puts all points on finitely many vertical curves.

Conversely partition the punctures into two parts as evenly as possible. Give one point on the smaller side multiplicity two when $q$ is odd. The resulting zero and pole divisors have the same degree $\lceil q/2\rceil$ and give a rational function over $K$. On the open curve it is finite onto $\Gm$. After one enlargement of $S$, its finite model gives integral preimages of $2^n$ over fields of degree at most $\lceil q/2\rceil$. Infinitely many vertical curves result. Choose one outside the proposed closed set in the sense of noncontainment and vary the second coordinate through powers of $2$.

For the punctures $0,1,\infty$ one can take roots $x$ of
\[
 x^2-(2+2^n)x+1=0 .
\]
Both $x$ and $x-1$ are units away from $2$ since $(x-1)^2=2^nx$. The unbounded supply of quadratic fields is consistent with the fact that in any one field with fixed allowed places the first factor has only finitely many integral points by the unit equation. This surface does not have potentially dense integral points.

\section{When one field suffices}\label{sec:density}

Potential density means that the integral points are Zariski dense for one finite extension and one finite set of allowed places. The model convention in \Cref{sec:affine} gives the same notion as allowing a choice of model in \cite[Definition 1.5]{BJ}. Indeed any generic isomorphism spreads after one enlargement. Unlike the bounded-degree construction, we must now keep both the field and the places fixed as we move between fibres.

\begin{theorem}\label{thm:dense}
Let $Y$ be a geometrically integral affine surface over a number field. Integral points are potentially dense in either of the following cases, without any of \VV, \GG\ or \SSha.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\bk(Y)=0$ with the resolution convention of \Cref{sec:affine}.
\item $Y$ is smooth and special with $\bk(Y)=-\infty$.
\end{enumerate}
For smooth affine surfaces with $\bk\in\{-\infty,0,2\}$, potential density is equivalent to specialness.
\end{theorem}

\subsection{A multisection with at most two punctures}

We give the fibre argument used for the ruled case of \eqref{eq:minimal}. Suppose a projective surface over $\PP^1$ has smooth rational general fibre with one or two punctures from the boundary. Suppose a horizontal rational curve is not contained in the boundary and the reduced inverse boundary on its normalization has at most two geometric points. After a finite extension, split the normalization and its punctures. Its open part has infinitely many integral points on a fixed model after enlarging the set of places. This follows by spreading the parameter map and using integral parameters or powers of $2$. Arrange also that the number field $L$ has a complex place and that the allowed set $T$ has size at least two. The points meet infinitely many distinct good fibres. Each of these fibres therefore has an integral point for the given model, and its completion is a split rational curve.

For each such fibre take that point as parameter zero for one puncture or as the identity for two punctures. The additive group of integers supplies infinitely many parameters in the former case. For a split torus the rank of $\OO_{L,T}^\times$ is positive. For conjugate punctures over $L_1/L$ quadratic the norm-one units have rank
\[
 \#T_{L_1}-\#T\ge1,
\]
since the norm image contains the squares of the base units and the complex place splits. Except at finitely many extra primes depending on this fibre, the standard parameters map integrally by spreading. At the extra primes the permitted set is open about the original point. The preimage in the additive group contains a nonzero ideal and in the unit group contains a finite-index subgroup by congruences. Thus the fixed allowed set still works. Compare \cite[Corollary 2.10]{Coc}. Infinitely many points on each of infinitely many distinct fibres are dense.

\subsection{The anticanonical complement}

It suffices to prove potential density on the source of \eqref{eq:minimal}. A dominant morphism spreads after a single enlargement and carries a dense set to a dense set. For $W_0=\PP^2$ the boundary is a reduced cubic. The smooth case is covered by Hassett--Tschinkel \cite[Theorem 7.2]{HT} and the singular cases by Coccia \cite[Theorem 1.2]{Coc}, except for three concurrent lines. The exception cannot occur here. Blowing up the triple point with the reduced inverse boundary makes the log canonical class linearly equivalent to the negative of the exceptional curve by the blowup formula. Even after specialization in \Cref{app:zero}, the map from the complement to $Y$ lifts rationally to $X_1$. At every prime of the blowup outside the new boundary the lift is defined at the generic point and lands in $X_1\setminus D_1$ by properness over $Y$. At a boundary prime the logarithmic differential calculation of \Cref{app:zero} applies. Thus a nonzero log pluricanonical form of the original pair pulls back to this blowup, a contradiction.

On a Hirzebruch surface $\mathbb F_n$ take a section $S$ of square $-n$ and fibre $F$. The boundary $A_0$ has class $2S+(n+2)F$. If $S$ is not a component then $0\le S\cdot A_0=2-n\le2$, and the preceding argument applies. If it is a component, the remaining horizontal part is another section $H$ since the boundary is reduced and has fibre degree two. Write $r$ for the number of vertical fibres in it. Adjunction gives $S\cdot H+r=2$. Remove from the base these $r$ values and the images of intersections of the two sections, at most two points altogether. If necessary remove one point to have affine base. The complement of the two ordered sections over the resulting open is a $\Gm$-torsor by the changes of coordinates preserving zero and infinity. After splitting the removed points the base is $\A^1$ or $\Gm$ and has trivial Picard group. The torsor is a product, whose integral points are potentially dense. This proves part (i).

\subsection{Smooth affine surfaces of negative log Kodaira dimension}

For part (ii) use the affine ruling theorem in the form of Dubouloz--Kishimoto \cite[Theorem 2]{DK}. After a finite extension there is an $\A^1$-fibration onto a smooth curve with split generic fibre. Complete the base to $C$, write $f:Y\to C$ and denote its missing fibres by $P$. Since $Y$ is special, $\delta_f(m)\le0$. Apply \Cref{lem:covers}(ii) with the minimum weights. For the resulting finite map $h:C'\to C$, set
\[
 C'{}^\circ=C'\setminus h^{-1}P,\qquad
 V=\operatorname{Norm}(Y\times_C C'{}^\circ).
\]
The map $V\to Y$ is finite surjective since $f$ avoids $P$ and the restricted base cover is finite there. The product is integral by geometric integrality of the generic fibre and flatness of the finite base change.

Each geometric fibre of $V\to C'{}^\circ$ has a relatively smooth point. Indeed take a smooth point of a component of minimum multiplicity $m_b$ away from the other components. Locally the old base parameter is $ux^{m_b}$ with $u$ a unit. After the base change of index $e$ divisible by $m_b$, absorb the units in an \'etale neighbourhood. The normalized branches have equations $x=\zeta y^{e/m_b}$ with $y$ the new base parameter. Together with a parameter along the old component this gives smooth coordinates over the new base. The map of surfaces may ramify. Related base changes occur in the function field argument of Zhu \cite[Lemma 3.6]{Zhu}.

Over a dense open $C_1\subset C'{}^\circ$ we have a product with $\A^1$ since the generic fibre is split. At the finitely many omitted base points choose relatively smooth points as above. Choose a single number field $L$ defining all the data and the selected points, and one set $T$ of places over which they spread. Make the omitted base points disjoint sections, preserving relative smoothness along the chosen lifts, the product over $C_1$, and the morphism to the fixed model of $Y$. Include the primes above $2$. We may take an affine model of $V$ since it is finite over an affine surface.

The log degree of $C'{}^\circ$ is nonpositive. After a further fixed extension and enlargement it has infinitely many integral points. For the rational cases use the split parameters. In the complete genus-one case obtain a nontorsion point as in \Cref{prop:minimum}, whose construction uses only classical height theory. Consider such a point $t$ with generic value in $C_1$. Only finitely many $v\notin T$ reduce $t$ into the omitted sections. At each of these places relative smoothness and Hensel's lemma give an integral lift over $t$ by starting at the chosen point in the special fibre. The product over the generic value converts this lift into a local affine parameter $z_v$. By openness there is an allowed ball $z_v+\mathfrak p_v^{r_v}\OO_v$ with $r_v\ge0$.

Choose $d_v\ge0$ bounding the pole of $z_v$ at each of these temporary places. In the fractional ideal $\prod_v\mathfrak p_v^{-d_v}$ of $\OO_{L,T}$ the Chinese remainder theorem gives a translate of $\prod_v\mathfrak p_v^{r_v}$ meeting all the balls, with both products over the temporary places only. There are infinitely many such global parameters, integral at all other places outside $T$. The product model there and the chosen balls here ensure integrality everywhere required. No temporary place enters $T$. We obtain a dense set on $V$ over this one ring, proving part (ii).

Finally \Cref{thm:special} gives the classification in dimensions zero and two of the log canonical series. For nonspecial surfaces the proper closed sets of \Cref{prop:residual,prop:orb} exclude potential density using only \VV. This completes \Cref{thm:dense}.

\section{Concluding remarks}\label{sec:end}

The conversion of specialization into an algorithm has two separate costs. We need a bound on the degrees of maps to the total space and a way to account for all sections to which the bound does not apply. Even for a fixed geometric open, computing a slope near the endpoint of \eqref{eq:tau} is a different problem from the promised-coefficient search. It would be useful to know when one can compute that endpoint with certified two-sided errors.

On surfaces an infinite answer has a finite description because every unresolved positive-dimensional piece is a curve. In higher dimension it is natural to ask for an analogue when the intrinsic exceptional locus has higher-dimensional components admitting accessible fibrations. Merely bounding the isolated points does not give such descriptions.

For special smooth affine surfaces of log Kodaira dimension one, the last step in the negative-dimension proof would have to handle forms of $\Gm$. The finite-index calculation on a fixed torus works when one already has an integral point. It does not supply that point in a moving family. In particular the image of a unit group in a product of local residue groups can be proper. The local lifts used for affine lines therefore leave a genuine global condition in this case. We draw no general positive conclusion on potential density there.

\section*{Use of AI}
OpenAI's Codex assisted with the development of the arguments, literature checks, writing and revision. Separate AI readers examined individual sections and the assembled manuscript. These checks do not constitute journal peer review or formal verification. We cite the results listed in \Cref{sec:intro} and have not independently verified the proofs of the cited preprints.

\clearpage
\appendix
\section{The elliptic input and finite descent}\label{app:descent}

Here we prove the stopping rule for \Cref{sec:curves}. We use ordinary elliptic curve theory over number fields, including the Mordell--Weil theorem, Kummer theory and the N\'eron--Tate quadratic height. We never need to know the order of a Tate--Shafarevich group.

\begin{lemma}\label{lem:descent}
Let $A$ be an elliptic curve over a number field $K$. One can decide whether a given torsor $T$ for $A$ has a rational point and compute generators and relations of $A(K)$.
\end{lemma}
\begin{proof}
By OpenAI \cite[Theorem 1.1]{TS} applied to $A/K$, the group $\Sha(A/K)$ is finite. We expand the descent argument in \cite[p.~3, items (ii)--(iii)]{Poo}. Recall that $\Sha(A/K)$ is the kernel of restriction from $H^1(K,A)$ to the product of the local groups $H^1(K_v,A)$.

\paragraph{Finite levels.}
For each $n\ge1$ we use the computable $n$-Selmer group $\Sel_n(A/K)$ in $H^1(K,A[n])$ consisting of classes mapping to zero in every $H^1(K_v,A)$. See \cite[Theorem 8.4.6 and Remark 8.4.7]{Book}. Outside bad reduction, infinity and primes dividing $n$, the local condition is unramified. Indeed the Kummer image is unramified by finite \'etale multiplication on the good model. Its size is that of the $n$-torsion of the residue group by reduction and invertibility on the formal group. This equals the size of the unramified group, the cokernel of Frobenius minus one on $A[n]$.

A cocycle representing a Selmer class gives an affine action on the finite set $A[n]$. Its kernel fixes $A[n]$ pointwise and kills the cocycle. The corresponding Galois field has degree at most $(n^2)!$ and is unramified outside the indicated places. Effective Hermite--Minkowski enumeration suffices. Indeed a local extension of ramification index $e$ has different exponent at most $e-1+v_{\rm top}(e)$, with integral valuation, by differentiating an Eisenstein polynomial over the maximal unramified subextension. The valuations of distinct nonzero terms in the derivative at a uniformizer are distinct modulo $e$, and the leading term supplies the bound. This bounds the discriminant in bounded degree. Retain only Galois extensions unramified outside the indicated places. Over the compositum of the retained fields and $K(A[n])$, compute finite-group cocycles and impose the finitely many remaining local conditions. A local cobounding point is fixed by the subgroup on which the cocycle vanishes. Thus we can test over the corresponding completion of the compositum using the local decision procedure of \Cref{subsec:local} and real closed field decision at infinity. The equations express the action of each decomposition group element on coordinates.

\paragraph{Rank and representatives.}
For integers $j\ge1$ write $\rho=\operatorname{rank}A(K)$ and $b_j=\max\{b\in\Z:2^{jb}\le\#\Sel_{2^j}(A/K)\}$. The Selmer exact sequence gives
\[
 \#\Sel_{2^j}(A/K)
   =2^{j\rho}\#A(K)[2^j]\,\#\Sha(A/K)[2^j].
\]
Thus $b_j\ge\rho$ and equality holds eventually. Enumerate levels and rational points in parallel until some level has $2^{b_j}\# A(K)[2]$ representatives distinct modulo $2A(K)$. Distinctness is decidable by solving finite doubling fibres. There are exactly $2^\rho\#A(K)[2]$ classes. On stopping we know $\rho$ and a complete system $R_i$ of representatives.

\paragraph{Generators and relations.}
Use the nonnegative height $h$ of a smooth plane Weierstrass cubic with the origin a flex. Doubling pulls the hyperplane bundle back to its fourth power. Apply \Cref{lem:compare} in both directions to the doubling and fourth Veronese tuples on this bundle, with a nowhere-zero comparison section. To ensure both maps embed, tensor both tuples first with the original embedding tuple, adding the same height to both sides. This gives $|h(2P)-4h(P)|\le C$ with computable $C$. Consequently
\[
 \left|\widehat h(P)-4^{-j}h(2^jP)\right|\le C/(3\cdot4^j),
 \qquad \widehat h(P)=\lim_{j\to\infty}4^{-j}h(2^jP).
\]
If $P=R_i+2Q$, the canonical seminorm gives
\[
 \sqrt{\widehat h(Q)}\le
 \tfrac12\left(\sqrt{\widehat h(P)}+\max_i\sqrt{\widehat h(R_i)}\right).
\]
For $h(P)$ above a rational bound exceeding $\max_i h(R_i)+2C/3$ this strictly decreases canonical height. Northcott finiteness terminates the descent. The representatives and the finite enumeration containing all points up to this bound therefore generate.

If a generating list is supplied separately, recover $\rho$ by enumerating its sums with coefficients zero or one and counting the distinct classes modulo $2A(K)$ by the same doubling test. Their number is $2^\rho\#A(K)[2]$. This route needs no Selmer calculation.

From a generating list of length $q$ enumerate integer relations until obtaining $q-\rho$ independent ones. Saturate their span in $\Z^q$. The saturation maps onto the torsion subgroup, so enumerate its finite image by repeated additions of basis images, identifying points by equality. The transition differences, as in \Cref{sec:curves}, give the exact relation lattice inside the saturation and hence inside $\Z^q$.

\paragraph{The torsor.}
Use a geometric point of $T$ to represent its class $\xi$ by a cocycle over a finite Galois extension of degree $d$. Then $d\xi=0$. Construct one lift $\beta$ in $H^1(K,A[d])$. In fact, summing the cocycle over the finite group with a minus sign gives a point whose coboundary is $d$ times the cocycle. Divide that point by $d$ over a finite extension and subtract the coboundary of the result from the original cocycle. All lifts are obtained by adding the Kummer images of $A(K)/dA(K)$, now computable. For $m=j!$ in succession test whether multiplication by $m$ takes any class of $\Sel_{md}(A/K)$ to one of these lifts in $H^1(K,A[d])$. Each comparison takes place over a common finite Galois extension, since coboundaries with values in $A[d]$ can be tested there.

Failure proves $\xi\ne0$. Success implies $\xi\in m\Sha(A/K)$ by the Selmer exact sequence. Run these tests in parallel with a rational point search on $T$. If $\xi\ne0$, a factorial killing the finite group forces failure. If $\xi=0$, the point search succeeds.
\end{proof}

\section{Height balls for the additive parameters}\label{app:lattice}

The number of allowed places in the next lemma includes the archimedean ones. Absolute height gives one common budget shared by all these places.

\begin{lemma}\label{lem:lattice}
For a number field of degree $d$ and a finite set $S$ of $s$ places including all archimedean places,
\[
 \#\{z\in\OO_{K,S}:h(z)\le\log B\}\asymp B^d(\log B)^{s-1}
 \qquad (B\to\infty).
\]
\end{lemma}
\begin{proof}
Write $\|\,\|_v$ for the moduli of \Cref{sec:heights}, so that $d h(z)=\sum_{v\in S}\log^+\|z\|_v$ on this ring, taking $\log^+0=0$. Its diagonal image in the product of the additive groups $K_v$ is a discrete cocompact lattice. Discreteness follows from the product formula. To see cocompactness, first translate the finite coordinates into the local integer rings using fractional ideals and Chinese remainders. Reduce the archimedean coordinates into an ordinary bounded fundamental parallelepiped for $\OO_K$. These domains also give a measurable fundamental set with compact closure.

Put $R_0=d\log B$. Cover the region by boxes $\|z_v\|_v\le\exp(n_v)$ where the $n_v$ are nonnegative integers and $\sum n_v\le R_0+s$. Each box has volume $O(\exp(\sum n_v))$ even after enlargement by a bounded fundamental set, hence the same upper bound on its lattice count. There are $O((1+j)^{s-1})$ vectors with sum $j$. Summing by $j$ gives $O(e^{R_0}(1+R_0)^{s-1})$.

For the lower bound reserve one archimedean place. At each of the other places independently choose an upper log modulus in $[R_0/(3s),R_0/(2s)]$. At infinity use integer upper ends and half-open shells of log width one. At a finite place use multiples of $\log\#\kappa(v)$ and take exactly that log modulus. Spend the remaining budget at the reserved place, again using log width one. The resulting disjoint products lie in the height region and each has volume comparable to $e^{R_0}$. Every radius tends uniformly to infinity. Trimming a fixed Euclidean width from both sides at infinity keeps a fixed positive fraction of the volume. At the finite places large shells are invariant under bounded translations. With the trim chosen larger than the widths of the fundamental set, every point of the trimmed product belongs to a translate indexed by a lattice point of the original product. Each product thus contains $\gg e^{R_0}$ lattice points. There are $\gg R_0^{s-1}$ products, including the single reserved shell when $s=1$.
\end{proof}

\section{Covers with prescribed indices}\label{app:covers}

To get an \'etale cover of the surface we arrange indices dividing every multiplicity. To get a smooth point on each fibre after normalization we use multiples of the minimum.

\begin{lemma}\label{lem:covers}
Let $C$ be a smooth projective connected curve over an algebraically closed field of characteristic zero. Give finitely many points weights $w_b\in\{2,3,\ldots\}\cup\{\infty\}$ and all others weight one. Let $P$ be the infinite weights and $\delta$ the expression in \eqref{eq:delta}. There is a connected smooth projective finite cover $h:C'\to C$ as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\delta>0$, every index over $b\notin P$ is exactly $w_b$.
\item If $\delta\le0$, every index over $b\notin P$ is a multiple of $w_b$, and $2g(C')-2+\# h^{-1}P\le0$.
\end{enumerate}
One can find such covers over finite extensions of an explicit field of definition by search.
\end{lemma}
\begin{proof}
Over $\C$ use the presentation of the fundamental group of the punctured surface by handle pairs and loops around the marks, with product of commutators times product of loops equal to one. Prescribe a finite group image in which each finite mark has the required order. Its regular action is transitive and gives that order on every sheet. Riemann existence \cite[Theorem 3.4]{Mil} and completion yield the cover. For exact orders away from $P$, Riemann--Hurwitz gives
\[
 2g(C')-2+\# h^{-1}P=\deg(h)\delta
\]
regardless of the orders at $P$.

If $P\ne\varnothing$, give the finite marks independent cyclic generators of the prescribed orders. Let one puncture cancel their product and all remaining generators be trivial. If $P$ is empty and the genus is positive, a loop of order $a$ can be realized as the inverse of a commutator. Use an $a$-cycle on one copy of $a$ letters and the involution exchanging that copy with a second one. Their commutator is a product of two inverse cycles on the copies, of order $a$. Use a direct product of these representations on the first handle and trivial remaining handles. With no marks use the identity.

Suppose now $C=\PP^1$, $P=\varnothing$ and the nontrivial orders are $a_1,\dots,a_r$. For $\delta>0$ we have $\sum_i \pi/a_i<(r-2)\pi$. There is a compact convex hyperbolic polygon with successive angles $\pi/a_i$. Indeed let its sides be tangent to a circle of radius $R$. Consecutive tangency radii should make angles $2\theta_i$ where, by the right triangle angle formula,
\[
 \sin\theta_i=\frac{\cos(\pi/(2a_i))}{\cosh R},\qquad 0<\theta_i<\pi/2 .
\]
The sum of the $\theta_i$ decreases continuously from a limit greater than $\pi$ to zero. Choose it equal to $\pi$. In the Klein disc centred at the circle centre the tangents form the required polygon. The right triangles put each consecutive intersection inside the disc. Products of consecutive side reflections have the required orders and multiply to the identity.

For $\delta\le0$ and at most two marks, move them into $\{0,\infty\}$ and use a power map of degree their least common multiple. Four marks must all have order two and admit the double cover branched there. More marks are impossible. With three marks use a Euclidean or spherical triangle of angles $\pi/a_i$ according as their sum equals or exceeds $\pi$. In the spherical case the polar side lengths $\pi-\pi/a_i$ satisfy strict triangle inequalities and have sum less than $2\pi$ since all angles are at most $\pi/2$. Again take products of consecutive reflections.

For all reflection constructions use three-dimensional matrices in the hyperboloid model, ordinary spherical coordinates or affine homogeneous coordinates, respectively. Generate a finite type $\Z$-algebra by the entries of the matrices and their inverses. For each required nonidentity power invert a nonzero entry of its difference from the identity. Reduction at a maximal ideal gives a finite field and hence a finite matrix group preserving every required order.

Over other algebraically closed fields first work over the algebraic closure of a finitely generated field of definition embedded in $\C$. Spread the finite cover, smooth curves and complete ramification divisor with its marked points, shrinking for geometric integrality and preserving the divisor identities and distinctness. Specialize at an algebraic point. Alternatively enumerate finite maps, computing their ramification divisors, genera and fibres until the conditions hold. The existence argument guarantees termination.
\end{proof}

\clearpage
\section{Reduction of the affine case of log Kodaira dimension zero}\label{app:zero}

We prove the assertion \eqref{eq:minimal} of \Cref{lem:sweep}. Work first over $\C$, using the notation of \eqref{eq:boundary}. The boundary supports a big nef divisor. We will retain this property while making the log canonical bundle trivial and removing exceptional curves. It is what ultimately excludes a ruled surface over a curve of positive genus.

\subsection{Making the log canonical divisor principal}

Since $K_T+B$ is semiample of Iitaka dimension zero, take $m>0$ with $m(K_T+B)=\divi(h)$. Normalize $T$ in the extension generated by one $m$-th root of $h$, obtaining a finite dominant $q:Z\to T$. At each prime divisor the valuation of $h$ is divisible by $m$. After dividing by a power of a uniformizer we take the root of a unit, so the map is unramified in codimension one. For $B_Z=(q^{-1}B)_{\rm red}$ and compatible canonical divisors,
\begin{equation}\label{eq:index}
 K_Z+B_Z=q^*(K_T+B)=\divi(h^{1/m}).
\end{equation}
This equality of Weil divisors makes the left side Cartier. The support of $B_Z$ is that of $q^*P_T$.

Let $r:W\to Z$ be the minimal resolution of the surface singularities, with exceptional curves $E_i$ and strict transform $B'$. We do not yet resolve the boundary. Write
\begin{equation}\label{eq:disc}
 K_W+B'=r^*(K_Z+B_Z)+\sum_i a_i E_i.
\end{equation}
All $a_i$ are integers by \eqref{eq:index}. Each $K_W\cdot E_j\ge0$, since adjunction and negative self-intersection would otherwise make $E_j$ a smooth rational $(-1)$-curve, excluded by minimality. Also $B'\cdot E_j\ge0$. The exceptional intersection matrix $M$ has negative definite form and nonnegative off-diagonal entries. Thus $Ma\ge0$ implies $a\le0$. Indeed if the positive part $a^+$ were nonzero, then $(a^+)^{\mathsf t}Ma\le(a^+)^{\mathsf t}Ma^+<0$.

Over each singular point on $B_Z$ the exceptional fibre is connected and meets $B'$. All its $a_i$ are strictly negative. Otherwise intersecting \eqref{eq:disc} with a zero-coefficient component forces its neighbours to have zero coefficient and the component to miss $B'$. Propagation contradicts the intersection with $B'$. Put $A=(r^{-1}B_Z)_{\rm red}$. The integrality of the coefficients now gives
\begin{equation}\label{eq:minus}
 K_W+A\sim-G\qquad\text{for some effective }G .
\end{equation}
Here only components over the boundary gain a unit in their coefficient.

A nonzero section of $l(K_{X_1}+D_1)$ exists for some $l>0$. Pull it back by $W\dashrightarrow X_1$ over $T$. This generically finite rational map is defined at codimension-one points by properness. By \eqref{eq:boundary}, a prime outside $A$ cannot have generic image in $D_1$. At a prime in $A$ the pullbacks of the simple normal crossings equations are units times powers of one uniformizer. At most one logarithmic differential of this uniformizer occurs in a top wedge. Thus the pullback extends to a nonzero section of $l(K_W+A)$, even without a normal crossings assumption on $A$. By \eqref{eq:minus} we get $G=0$. Moreover $W\setminus A$ maps dominantly and generically finitely to $Y$ via $T\setminus B$.

\subsection{Contraction to a smooth minimal surface}

Blow down smooth rational $(-1)$-curves successively, each time pushing the boundary forward with reduced structure. For one step $\beta:W\to W_1$ let $A_1=\beta_*A$, $x$ be the centre and $\epsilon\in\{0,1\}$ the coefficient of the contracted curve $E$ in $A$. Pushing forward gives $K_{W_1}+A_1\sim0$, and
\[
 K_W+A=\beta^*(K_{W_1}+A_1)
           +(1+\epsilon-\operatorname{mult}_x A_1)E .
\]
Intersection with $E$ shows $\operatorname{mult}_x A_1=1+\epsilon$. In particular the inverse rational map is regular on the complement of $A_1$ and lands in the preceding complement. The process stops by the drop in Picard number. On the smooth minimal surface $W_0$ the boundary $A_0$ is reduced anticanonical and we have the morphism \eqref{eq:minimal}. The effective big nef divisor $r^*q^*P_T$ is supported exactly on $A$. Its successive pushforwards stay big and nef as in the proof of \Cref{lem:sweep}. Thus $A_0$ is nonempty and connected.

The ordinary Kodaira dimension of $W_0$ is negative since $K_{W_0}\sim-A_0$. By the classical classification of minimal surfaces (see \cite[Theorems 7, 8 and 11]{Li}) it is the plane or a geometrically ruled surface. In the latter case let the base be $C$ and suppose $g(C)\ge1$. As $A_0$ has fibre degree two, it has a horizontal component $H$. Adjunction gives
\[
 2p_a(H)-2+(A_0-H)\cdot H=0.
\]
The normalization of $H$ dominates $C$, so $p_a(H)\ge g(C)\ge1$. It follows that $g(C)=1$ and $H$ misses all other components. Therefore $A_0=H$ by connectedness. For a geometrically ruled surface $W_0=\PP_C(\mathcal E)$ write $\xi$ for the quotient class. We have $\xi^2=\deg\mathcal E$, and consequently
\[
 K_{W_0}^2=\bigl(-2\xi+\pi^*(K_C+\det\mathcal E)\bigr)^2=8(1-g(C))=0.
\] A single curve of square zero cannot support a divisor of positive square. Thus the ruled case has rational base and gives a Hirzebruch surface.

Finally the resulting surface, reduced divisor and morphism can be chosen over a finite extension of $K$. Spread these final data, retaining a point in the complement at which two target coordinates have independent differentials on the source. Preserve reducedness by keeping the singular locus of the projective boundary at most zero-dimensional, and preserve the nonzero differential minor. Specialize at an algebraic point. Alternatively enumerate planes and Hirzebruch surfaces, anticanonical equations and maps on finite covers, testing reducedness and dominance. This proves \eqref{eq:minimal} with effective field of definition.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\raggedright
\bibliographystyle{alpha}
\bibliography{refs}
\endgroup
\end{document}